\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=27mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,fancyhdr,xcolor}
\definecolor{ink}{RGB}{19,65,97}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Positive cosine pressure for many bases and arbitrary linear observations},
  pdfauthor={Mark Gladden - Astra 6.3},
  pdfsubject={Dynamical systems and ergodic theory},
  pdfkeywords={dynamical pressure, lacunary cosine sums, pairwise multiplicatively independent bases, linear projections, R\'enyi entropy, phase transitions, simultaneous upper tails}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cP}{\mathcal P}
\newcommand{\cG}{\mathcal G}
\newcommand{\cU}{\mathcal U}
\newcommand{\cL}{\mathcal L}
\newcommand{\Ent}{\mathsf H}
\newcommand{\MI}{\mathsf I}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\emp}{\varnothing}
\newcommand{\smallset}{\smallsetminus}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\spanr}{span}

\title{\vspace{-1.6em}\bfseries Positive cosine pressure for many bases\\
and arbitrary linear observations}
\author{Mark Gladden - Astra 6.3\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We compute the limiting log integral per iterate for nonnegative
combinations of cosine characters under multiplication by integer
bases with pairwise irrational log ratios. The initial angles are
real linear forms in a common parameter, possibly dependent or repeated.
The answer maximizes a sum of product pressures with coordinates fixed at
zero, less a volume cost given by row rank. Two orders enter the maximum.
The time for which a row stays near zero determines its pressure gain,
whereas the width of its strip determines its rank cost. The formula
includes the volume of exponentially shrinking strips. For a single
group with $d$ used rows in general position in $m$ parameters, the
unrestricted pressure has exactly $(d-m)_+$ corners along each ray
$sG$, $s>0$, in this polynomial class, even for a single mixed
character. For arbitrary rows we characterize when increasing base
order suffices for all such polynomials in the unrestricted problem.
We obtain simultaneous upper-tail exponents across transitions at
thresholds strictly below the component maxima. The geometric input
is an exact rectangular R\'enyi entropy formula for blockwise linear
images of digit series. Joint digits are mutually independent across
streams and steps. One digit may couple several speeds, and several
columns may contribute to the same output.
\end{abstract}

\section{The pressure and the two orders}\label{sec:main}

Consider, for example, the integral of
\[
 \exp\left(s\sum_{j=0}^{n-1}
   \cos\big(2\pi(2^j+3^j+5^j)x\big)\right)
\]
over the unit circle. An interval $|x|\le e^{-nv}$ controls the angle
$b^j x$ up to time $nv/\log b$, to within a bounded number of iterates.
The three times differ. As $s$ increases, the maximizing exponent $v$
in Theorem~\ref{th:gp} changes twice, from $0$ to $\log2$ and then to
$\log3$. With several parameters,
one has to choose both the directions of concentration and their widths.
Linear dependence can make a whole family of extra restrictions free.

\subsection{Data and formula}
Let $E$ be a finite index set. Throughout, the integer bases $b_i\ge2$
satisfy
\begin{equation}\label{eq:logs}
 \ell_i=\log b_i,\qquad \ell_i/\ell_j\notin\mathbb Q
 \quad(i\ne j).
\end{equation}
Logs are natural. Write $\T=\R/\Z$ with Haar probability, $T_i z=b_i z$
on $\T$, and $T_g=\prod_{i\in g}T_i$. A partition $\cG$ of $E$ specifies
the observation groups. Condition \eqref{eq:logs} holds across groups as
well. Give each $g$ a duration $d_g>0$ and a polynomial
\begin{equation}\label{eq:class}
 F_g(z)=c_g+\sum_{k\in K_g}c_{g,k}\cos(2\pi k\cdot z),
 \qquad K_g\subset\Z^g\smallset\{0\}\ \text{finite},\quad c_{g,k}\ge0.
\end{equation}
The constants $c_g$ are arbitrary real numbers. We call this the positive
cosine class. Write $S_N F_g=\sum_{j=0}^{N-1} F_g\circ T_g^j$.
For $S\subseteq g$ define the normalized product pressure
\begin{equation}\label{eq:pin}
 P_g(S)=\lim_{N\to\infty}\frac1N\log
 \int_{\T^{g\smallset S}}\exp S_N F_g(0_S,z_{g\smallset S})\,dz_{g\smallset S}.
\end{equation}
We call fixing the coordinates in $S$ at zero \emph{pinning} them.
Precisely the complement is integrated. In particular $P_g(g)=F_g(0)$.

Fix $m\ge1$ and real linear forms $A_i$ on $\R^m$, possibly zero or repeated. We
write $r(J)=\dim\spanr\{A_i:i\in J\}$. The groups use the \emph{same}
parameter $x$. In an angular argument $A_gx$ denotes $(A_i x\bmod 1)_{i\in g}$.
Let $\Omega\subset\R^m$ be bounded and measurable and contain a neighborhood
of zero. Put $L_i=d_{g(i)}\ell_i$, $\cU=\prod_{i\in E}[0,L_i]$. For
$a\in\cU$ and fixed $C_i>0$ set
\[
 \Omega_n(a)=\{x\in\Omega:\abs{A_i x}\le C_i e^{-na_i}\ (i\in E)\}.
\]
The strips use the real forms before reduction modulo one. For
$u\in\cU$ put
\begin{align}
 c(u)&=\int_0^\infty r(\{i:u_i>v\})\,dv,\label{eq:rank}\\
 \cP(u)&=\sum_{g\in\cG}\int_0^{d_g}
 P_g(\{i\in g:u_i/\ell_i>\tau\})\,d\tau,\qquad
 D(u)=\cP(u)-c(u).\label{eq:D}
\end{align}

\begin{theorem}[Pressure on real strips]\label{th:main}
For the fixed data above,
\begin{equation}\label{eq:main}
 \lim_{n\to\infty}\frac1n\log\int_{\Omega_n(a)}
 \exp\left(\sum_{g\in\cG} S_{\lfloor nd_g\rfloor}F_g(A_gx)\right)\,dx
 =\max_{a\le u\le L}D(u).
\end{equation}
The integral uses unnormalized Lebesgue measure. At $a=0$ one may omit
the strips. If $A_gx$ is replaced by $A_gx+y_{g,n}$, with arbitrary
$y_{g,n}\in\T^g$ constant in $x$, the right side bounds the limsup
from above. These statements extend
to the uniform closure of \eqref{eq:class}.
\end{theorem}

A strip of width $e^{-nu_i}$ pins row $i$ for about $nu_i/\ell_i$
iterates. In \eqref{eq:D} the order of these times within a group matters,
while \eqref{eq:rank} orders the physical exponents $u_i$ across all
groups. Both orders are weak orders, and a tie in one can be strict in
the other. The optimization is finite once the pressures are known.
The two families of ordering hyperplanes cut the feasible box into
polytopes on each of which $D$ is affine. In fact $D$ is concave.
An unused row can still cost volume in \eqref{eq:main}.

Here are two consequences for finite polynomials in a single group of
duration one, without translations. We omit its subscript. In the
absence of prescribed row strips we first set zero
rows to zero in the potential and omit them. We then delete unused
coordinates, namely those occurring in no positive term. For a vector of
potentials we use the union of their supports.

\begin{theorem}[General position]\label{th:gp}
Suppose the $d$ remaining rows are in general position, meaning every
subset of size at most $m$ is independent. Order them by increasing base.
Write $P_j=P(\{1,\ldots,j\})$, $P_0=P(\emp)$ and $g_i=P_i-P_{i-1}$.
On $e^{-nt}\Omega$ for $t\ge0$ the log integral per $n$ tends to
\begin{equation}\label{eq:gp}
 \max_{v\ge t}\left\{P_0+\sum_{i=1}^d g_i\min(1,v/\ell_i)-mv\right\}.
\end{equation}
At $t=0$ on every ray $F=sG$ using all $d$ coordinates, the limit has
exactly $(d-m)_+$ corners for $0<s<\infty$, all with strictly positive
derivative jumps.
\end{theorem}

\begin{theorem}[Simultaneous upper tails]\label{th:tails}
Let $G=(G_1,\ldots,G_k)$ consist of finite polynomials \eqref{eq:class}
on one group, with arbitrary rows. Under uniform probability on $\Omega$,
put $Y_n=n^{-1}S_nG(Ax)$ and write $\cL(\lambda)=\max_{u\in\cU}
 D(u,\lambda\cdot G)$ for $\lambda\ge0$. For $y<G(0)$,
\begin{equation}\label{eq:tails}
 \lim_n n^{-1}\log\PP(Y_n>y)
 =\lim_n n^{-1}\log\PP(Y_n\ge y)
 =-\sup_{\lambda\ge0}\{\lambda\cdot y-\cL(\lambda)\}.
\end{equation}
Inequalities are componentwise. At each $\lambda>0$ every
$z\in\partial\cL(\lambda)$ satisfies, for every open neighborhood $O$ of $z$,
\begin{equation}\label{eq:local}
 \liminf_n n^{-1}\log\PP(Y_n\in O)\ge \cL(\lambda)-\lambda\cdot z .
\end{equation}
\end{theorem}

For integral rows and unrestricted input, a fundamental cube can be
centered at zero by periodicity. This includes a uniform common input
on the circle. Taking separate cosines in Theorem~\ref{th:tails} gives
the exponential rate of simultaneous largeness suggested in
\cite[\S2.4.2]{AGKPR} for bases satisfying \eqref{eq:logs}. The result
concerns upper orthants. It leaves signed deviations and a full vector
large deviation principle open here.

\subsection{Relation to earlier results}
For a single cosine, Aistleitner et al.\ \cite[Theorems A and B]{AGKPR}
treat successive frequency ratios tending to infinity and a single
integer geometric progression. Fr\"uhwirth, Juhos and Prochno
\cite[Theorems A and B]{FJP} treat continuous periodic functions in
the former setting and Lipschitz periodic functions in the latter.
With a common parameter even separate
tests have a singular initial law when the row rank is deficient.
For two bases, Fan \cite[\S6.7]{Fan} asks about the pressure for both
components of the mixed exponential in doubling and tripling.

An earlier unpublished calculation treats the diagonal case of two
bases $p<q$ satisfying \eqref{eq:logs}, with one potential and unit
duration. Set $\alpha=\log p/\log q$,
$A=P_0$, $B=P_1$ and $M=F(0)$. The formula is
\begin{equation}\label{eq:two}
 \max\{A,(1-\alpha)B+\alpha(M-\log q)\}.
\end{equation}
That calculation already uses the conditional density maxima, partial
pinning, two-base slicing
(compare \cite[Theorem 1.7(1)]{Algom}) and a recursion over overlapping
time intervals. It already yields the single crossing for a mixed
character with both frequencies nonzero. Thus the obstruction to
everywhere differentiability in Fan's problem, if the two-variable limit
exists, is already present there. We recover \eqref{eq:two} and its
localized form below without assuming the earlier calculation. We
make no claim of existence on the whole cosine--sine plane or of
convergence of Fan's tilted laws. A separate unpublished local
comparison with product pressure treats small smooth real potentials
on regular patches, including some curved inputs. Here the inputs
are linear, and the problem is to account for all strengths in the
positive class, including concentrations in several dependent rows.

The geometric issue arises when factors that must be kept together in
time use different spatial resolutions. Theorem~\ref{th:digits} below
computes the rectangular entropy rate of the resulting linear images.
Corso and Shmerkin \cite[Theorem 1.9]{CS} give the driven
self-similar theorem for a scalar contraction. Their product projection
formula \cite[Theorem 5.4]{CS} treats transverse projections. With one
spatial speed a rank induction from their Theorem~1.9 suffices here
even when some column subsets lose rank.
The proof for several speeds combines a conditional entropy estimate on
a distribution carrying large $q$-moment with a two-point argument
adapted from nonconformal entropy growth \cite{Rap,RR,Exact}.
The conditional estimate has one exceptional set for \emph{all}
directions, even inside a block of dimension greater than one.
Shmerkin and Usuki \cite[Theorem 6.1]{SU} assume $L^q$ flattening
for Markov-driven self-similar models. They deduce it from line
unsaturation and subexponential endpoint growth in their
Corollary~5.5. Theorem~\ref{th:driven} below treats different
contraction rates in different blocks of a single draw.

\paragraph{Roadmap.}
Section~\ref{sec:basic} develops the product-pressure estimates and
proves the lower bound. Sections~\ref{sec:driven} and~\ref{sec:digits}
prove the geometric result independently of the cosine problem.
Section~\ref{sec:upper} converts it into an integral estimate and proves
Theorem~\ref{th:main}. Section~\ref{sec:order} characterizes the rows
for which one order suffices. Section~\ref{sec:corners} proves strict
transitions and Theorem~\ref{th:gp}. Section~\ref{sec:tails}
realizes the subgradients in Theorem~\ref{th:tails}.

\section{Product pressures and the lower bound}\label{sec:basic}

\subsection{Marginals and distortion}
Work in one group $g$ and suppress $g$ when clear. For $S\subseteq g$ let
\[
 W_N=e^{S_NF},\qquad
 M_{S,N}(v)=\int W_N(v,z_{g\smallset S})\,dz_{g\smallset S},\qquad
 Z_{S,N}=M_{S,N}(0).
\]
For $H$ disjoint from $S$ let
\[
 R_{H,N}(v,z_H)=\frac{M_{S\cup H,N}(v,z_H)}{M_{S,N}(v)} .
\]
The preceding set $S$ will always be specified. This is a probability
density in $z_H$. All length-zero functions are one.

The log variation of $W_N$ between two points with coordinate distances
at most $D_i b_i^{-N}$ is $O(\sum_i D_i)$, by Lipschitz continuity and
a geometric sum. This bound passes to the retained coordinates of
marginals and ratios. We use $\asymp$ for two inequalities up to fixed
positive factors. Uniformly in the arguments and lengths,
\begin{equation}\label{eq:concat}
 M_{S,N+K}(v)\asymp M_{S,N}(v)M_{S,K}(T_S^Nv),\qquad
 Z_{S,N}\asymp e^{NP(S)} .
\end{equation}
Indeed, split each integrated variable into base cylinders of depth $N$.
On each product cylinder one may replace $W_N$ by its mean there up
to bounded factors. The $N$th iterate sends normalized cylinder volume
to Haar. At zero the log defect is bounded, which gives the limit by
subadditivity after adding a constant. Comparing lengths $jN$ with $j$
copies of $N$ and letting $j\to\infty$ gives the bounded error. Dividing
the two concatenations gives the same multiplicative estimate for $R$
with the retained variables advanced together.

The exponential series gives $W_N$ an absolutely summable Fourier series
with nonnegative coefficients. Consequently $R_{H,N}(0,\cdot)$ and its
marginals have maximum at zero. For $I\subseteq H$ the marginal maximum
is $Z_{S\cup I,N}/Z_{S,N}$. Its integral is one and distortion controls
the whole cylinder at zero. Hence
\begin{equation}\label{eq:cap}
 0\le P(S\cup I)-P(S)\le\sum_{i\in I}\ell_i .
\end{equation}

\subsection{A comparison with both normalizations}
The following is the Ginibre comparison for integer charges in
\cite[Appendix C.2, Theorems C.3 and C.4]{SS}. See also
\cite[Corollary 4.2.1, (4.2.13)]{Driver}.
The attribution to Messager, Miracle-Sol\'e and Pfister \cite{MMP}
follows \cite[Remark 4.2.2]{Driver} and \cite[reference 106]{SS}.
We include the calculation since a positivity property of the
\emph{unnormalized} covariance will be needed later.

\begin{lemma}\label{lem:comparison}
For the Fourier transform in the variables $H$,
\begin{equation}\label{eq:fourier}
 \abs{\widehat R_{H,N}(v,k)}\le\widehat R_{H,N}(0,k)\qquad(k\in\Z^H).
\end{equation}
In a torus probability proportional to $\exp\sum_j t_j\cos(K_j x)$,
where $K_j x$ denotes $2\pi$ times an integer linear form and $t_j\ge0$,
the covariance of any two cosine characters is nonnegative. Multiplied
by twice the square of the partition function, it has a power series
in the $t_j$ with nonnegative coefficients.
\end{lemma}

\begin{proof}
Write $\langle\cdot\rangle_\theta$ for expectation with phases
$\theta_j$ in the cosines and $Z_\theta$ for its partition function.
For any charge $D$ and phase $\phi$ multiply
$\langle\cos(Dx)\rangle_0-\langle\cos(Dy+\phi)\rangle_\theta$
by $Z_0Z_\theta$. Substitute $x=z-w$, $y=z+w$, preserving product Haar
by surjectivity. The test difference and the combined exponent become
\[
 2\sin(Dz+\phi/2)\sin(Dw+\phi/2),\qquad
 \sum_j 2t_j\cos(K_jz+\theta_j/2)\cos(K_jw+\theta_j/2).
\]
Expansion of the exponential gives nonnegative multiples of squares of
real integrals. Optimize over $\phi$. In the conditional density the
preceding input supplies the phases, and the test charge is extended by
zero on the other integrated coordinates. Constants cancel. Equivalently,
at each residual frequency $K$ the twisted coupling
$\sum_{K_j=K} t_j e^{i\theta_j}$ has modulus at most $\sum_{K_j=K}t_j$,
as required in \cite[Theorem C.4]{SS}. This proves \eqref{eq:fourier}
with the actual denominator at $v$.

For covariance use two untwisted copies and the product of the two
test differences. Each difference is a product of two sines times two.
The same expansion proves both assertions about covariance, as in
Ginibre's method \cite{Ginibre}.
\end{proof}

Adding a field $t\cos(2\pi z_i)$ to the exponent and sending $t$ to
infinity pins the initial coordinate $i$, after division by the
one-coordinate field integral. This follows by concentration at zero
for each fixed $N$. The mixed derivative of the log integral in two
such fields is nonnegative by Lemma~\ref{lem:comparison}. Integrating
on a rectangle of field strengths, the field normalizations cancel.
Passing first to pins and then to the pressure shows that $P$ is
supermodular, that is,
\begin{equation}\label{eq:super}
 P(U\cup V)+P(U\cap V)\ge P(U)+P(V).
\end{equation}
Indeed the field argument gives increasing single-element increments
after any common pins, which telescope to \eqref{eq:super}.
Likewise for $F=sG$ with $G$ in the positive class,
$P(S\cup\{i\})-P(S)$ is nondecreasing in $s\ge0$. The derivative in
$s$ before taking limits is ordered by integrating the covariance of
$S_NG$ with the added field.

\subsection{Smoothness and large strength}\label{sub:thermo}
The pinned pressures are real analytic in any finite list of real
coefficients. For clarity, code the unpinned coordinates by the one-sided
full shift on their product digit alphabet. Haar is the uniform Bernoulli
law and the lifted potential is H\"older. On each length-$N$ cylinder its
orbit sum has bounded variation uniformly in $N$. Thus the log integral
per iterate is topological pressure less the log alphabet size. We use
the full-shift pressure theorem and variational principle
\cite{PP,GKLM}, including analyticity of the log leading eigenvalue and
its derivative given by the equilibrium mean
\cite[Corollary 3.6]{GKLM}. The equilibrium has full support. In particular,
if $\varphi_S$ denotes the lifted pinned $G$, then
\begin{equation}\label{eq:var}
 P(S,sG)=\max_\nu\left(s\int\varphi_S\,d\nu+h_\nu\right)
            -\sum_{i\notin S}\ell_i ,
\end{equation}
over invariant shift probabilities, with indices in the group.
If all free coordinates are used, then
\begin{equation}\label{eq:large}
 P(S,sG)=sG(0)-\sum_{i\notin S}\ell_i+o(1)
 \qquad(s\to\infty).
\end{equation}
Indeed, every maximizing law for the mean alone makes each surviving
positive character equal to one at every time almost surely. On the
support $I$ of a frequency $k$, the integer matrix
$(k_i b_i^j)_{0\le j<|I|,\,i\in I}$ is nonsingular by Vandermonde.
The simultaneous congruences thus admit only finitely many phases on
$I$. Cover the used coordinates by such supports. The digit coding has
finite fibers, so every maximizing law has zero entropy. Comparison
with the zero orbit in \eqref{eq:var} shows that any limit of equilibria
maximizes the mean. Entropy is upper semicontinuous on the finite shift
by the infimum formula using word entropies, proving \eqref{eq:large}.
Unused free coordinates may first be integrated out with factor one.
Pinning other coordinates cannot cancel an occurrence with a positive
coefficient. Applying \eqref{eq:large} before and after the pin and
using monotonicity and analyticity shows that every used one-row
gain increases strictly from $0$ to $\ell_i$
on a positive ray. Section~\ref{sec:corners} proves the stronger
pointwise derivative assertion.

\subsection{Rank, concavity and a tent}
Selecting independent rows greedily in decreasing order of $u_i$
selects a basis of each strict upper level set before passing to smaller
values. In particular
\begin{equation}\label{eq:greedy}
 c(u)=\max_{I\ \mathrm{independent}}\sum_{i\in I}u_i .
\end{equation}
Every row is a combination of selected rows of weight at least its own.
For the pressure part put the coordinates of a group in any order
$\pi$ and let $g^\pi_i$ be the pressure increments on its successive
prefixes. For any subset $S$, $\sum_{i\in S}g^\pi_i\ge P_g(S)-P_g(\emp)$
by increasing increments. Integrate this inequality over time levels.
The order of decreasing $u_i/\ell_i$ gives equality throughout. Hence
\begin{equation}\label{eq:chain}
 \cP(u)=P_*+\min_\pi\sum_i g^\pi_i u_i/\ell_i,\qquad
 P_*=\sum_g d_g P_g(\emp),
\end{equation}
where orders are chosen within each group. This proves concavity of
$D$. It is also supermodular under coordinatewise maximum and minimum,
by the two threshold integrals, \eqref{eq:super} and submodularity of rank.

\begin{proof}[Lower bound in Theorem~\ref{th:main}]
Fix $a\le u\le L$. Extend the greedy basis of row forms to linear
coordinates in $\R^m$. Use a product of tents $(1-|y|/w)_+$, with
$w=\rho e^{-nu_i}$ in each selected coordinate and $w=\rho$ in the
others. For fixed sufficiently small $\rho>0$ the support lies in
$\Omega_n(a)$, since $|A_i x|\ll \rho e^{-nu_i}$ for every row.
The mass is comparable to $e^{-nc(u)}$ and the Euclidean Fourier
transform is nonnegative, including after the linear coordinate change.

Replace angle $i$ by zero at times $j<\lfloor nu_i/\ell_i\rfloor$.
A geometric sum bounds the total log error by a constant. Split each
group into the bounded number of consecutive stretches with constant
pins. On each stretch of length $N$ starting at $j$, the resulting
weight is a pinned $W_N$ evaluated on the free angles advanced by $j$.
Its Fourier series has nonnegative coefficients. After real linear
substitution, integration of the product against the tent keeps every
term nonnegative. Keeping just the zero multi-index on each stretch
gives its factor $Z_{S,N}$, with $S$ the pins. By \eqref{eq:concat}
the resulting lower bound is $\exp(nD(u)+O(1))$. Maximize over $u$.
\end{proof}

\section{Rectangular moments and convolution}\label{sec:driven}

This section concerns a general driven convolution. A single distribution
selected for its large contribution to a moment sum must have a local
entropy deficit in every possible direction in a speed block. We first
prove this assertion and then let the perturbation choose the direction.

\subsection{The model and its rates}
Let $X$ be compact metric, $T_*\colon X\to X$ continuous and uniquely
ergodic with invariant probability $m_*$. Let $\Delta(x)$ be a Borel
probability-valued map, weakly continuous off an $m_*$-null set, with
uniformly bounded support and a uniform finite bound on the number of
atoms, all its laws being discrete. Take finitely many blocks of
dimensions $d_p\ge1$. In $\bigoplus_p\R^{d_p}$ set
\[
 B=\bigoplus_p e^{-\chi_p}I_{d_p},\qquad
 \chi_p>0\ \text{distinct},\qquad
 \mu_x=\mathop{*}_{j\ge0}(B^j)_*\Delta(T_*^jx).
\]
The factors are independent for each fixed $x$. Write $\mu_{x,n}$ for the
convolution of the first $n$ factors. Coordinates of a single factor
may be dependent. This is the block contraction version of the setting
in \cite[Definition 1.1]{CS}.

Use half-open nested grids $\cE_n$ with side
$w_p(n)=2^{-\lfloor n\chi_p/\log2\rfloor}$ in every coordinate of
block $p$. Thus $1\le w_p(n)e^{n\chi_p}<2$. Write $\cE_n Z$ for the
cell label of a random vector $Z$. For fixed $1<q<\infty$ put
\[
 Q_n(\mu)=\sum_{R\in\cE_n}\mu(R)^q,\qquad
 T_q=-\lim_n\frac1n\int\log Q_n(\mu_x)\,dm_*(x).
\]
A projection $\pi$ below removes one line orthogonally in one block
$p$, acting identically elsewhere. Use orthonormal coordinates on the
remaining subspace, dropping zero-dimensional factors. Denote the rate
of the projected family by $T_{q,\pi}$. For a discrete law $f$ write
$\norm f_q^q=\sum_z f(z)^q$. The law $\mu_x^{(n)}$ places the full-law
cell masses at level-$n$ cell origins.

\begin{theorem}[Flattening and the symbolic rate]\label{th:driven}
The rates exist. Suppose that for every such projection in every block
\begin{equation}\label{eq:unsat}
 T_q<T_{q,\pi}+(q-1)\chi_p .
\end{equation}
For every $\sigma>0$ and fixed support bound there is $\eta>0$ such
that, for all sufficiently large $n$, every $x$ and every probability
$\nu$ on the level-$n$ lattice within that bound,
\begin{equation}\label{eq:flat}
 \norm\nu_q^q\le e^{-\sigma n}\quad\Longrightarrow\quad
 \norm{\mu_x^{(n)}*\nu}_q^q\le e^{-(T_q+\eta)n}.
\end{equation}
Suppose in addition that for almost every $x$ some integer $R\ge1$
and infinitely many $n$ separate all length-$n$ words in distinct
$\cE_{Rn}$ cells. Words are lists of positive-mass atoms of the factors
before convolution, so a collision counts as a failure. Then
\begin{equation}\label{eq:symbol}
 T_q=-\int\log\norm{\Delta(x)}_q^q\,dm_*(x).
\end{equation}
\end{theorem}

\begin{proof}[Existence and uniform upper estimates]
Two grids covering each other's cells with bounded multiplicity have
comparable moment sums and Shannon entropies differing by $O(1)$.
These facts follow by convexity of $t^q$ and by bounding the conditional
entropy of either label given the other. They apply also to coupled
points differing by a bounded number of mesh widths in each coordinate.
In particular we may translate grids, rotate within blocks, or use exact
exponential widths at bounded cost.

Split $\mu_x=\mu_{x,n}*(B^n)_*\mu_{T_*^n x}$ and group prefixes by
$\cE_n$. Each group stays within a fixed enlargement of its cell, hence
groups have bounded overlap after addition. Within a group convexity
bounds its normalized fine sum by a constant times the tail sum at
the rescaled mesh. The coarse prefix and full sums are comparable by
bounded displacement. Thus
\begin{equation}\label{eq:sub}
 Q_{n+l}(\mu_x)\le C Q_n(\mu_x)Q_l(\mu_{T_*^n x}).
\end{equation}
The same proof works in every projected space. Log sums are bounded
in magnitude by $O(n+1)$ from the support bound. Subadditivity after
adding a constant gives the averaged limits and the subadditive ergodic
theorem gives almost sure convergence to them with the stated sign.

We need the one-sided estimate
\begin{equation}\label{eq:uniform}
 Q_n(\mu_x)\le\exp(-nT_q+o(n))\quad\text{uniformly in }x.
\end{equation}
For each cell replace its indicator by a rescaled translate of a fixed
nonnegative continuous compactly supported majorant of the unit cube.
By bounded overlap the resulting log sum $F_n$ differs by $O(1)$ and
still satisfies \eqref{eq:sub} in logarithmic form with bounded defect
$C_0$. For fixed $l$, $F_l$ is bounded and continuous almost everywhere
by uniform tail truncation, discarding all forward digit discontinuities.
It is also equicontinuous in any blockwise linear image map on compact
families, uniformly over $x$, since supports are bounded and only
finitely many bumps occur at fixed length. Averaging the block inequality
over the $l$ offsets gives
\[
 F_n(x)\le l^{-1}\sum_{j=0}^{n-1}(F_l(T_*^jx)+C_0)+O_l(1).
\]
The empirical measures from arbitrary starts converge weakly to $m_*$
by compactness and unique ergodicity, so the averages converge uniformly
even for these bounded almost everywhere continuous functions.
Let $l$ tend to infinity to get \eqref{eq:uniform}.

More explicitly, for an image map $C$ write $F_l^C$ for the smoothed
log sum and $T_q(C)$ for its rate. If $a<T_q(C)$, choose $l$ with
$l^{-1}\int(F_l^C+C_0)\,dm_*<-a$. The defect $C_0$ can be taken
common on a compact family by the common support bound. The strict
inequality survives a small uniform change of $F_l^C$, so the same
offset estimate gives $Q_n(C'_*\mu_x)\le e^{-na}$ for all nearby
$C'$, all $x$ and all sufficiently large $n$. Use local orthonormal
frames or a fixed ambient space. Compactness of the line spaces and
\eqref{eq:unsat} therefore give a common $\delta>0$ such that for all
large $l$, all $x$ and all allowed $\pi$ in block $p$,
\begin{equation}\label{eq:uniformproj}
 Q_l(\pi_*\mu_x)\le
 \exp\big\{[-T_q+(q-1)\chi_p-3\delta]l\big\}.
\end{equation}
We can decrease $\delta$ at will. We need no common set of phases
of almost sure convergence for the projections.
\end{proof}

\subsection{A common exceptional set for all lines}\label{sub:shared}
In the scalar setting, \cite[Propositions 3.4 and 3.6]{CS} relate
projected covering counts to the $q$-mass of selected families.
Here the conditional probabilities of the selected children may vary
widely. We estimate their entropies directly.

Write $\Ent$ for discrete Shannon entropy, in nats. Enlarge every cell
$P\in\cE_t$ concentrically by a fixed factor $C>1$ and set
$M_t(P)=\mu_x(CP)$. Allow $x$ and the selected law to vary with $n$,
even along a subsequence. Fix an allowance $e_n\ge0$ with $e_n=o(n)$.
In the statement, conditional entropies given a specified parent are
taken under the law of $U$ at that parent.

\begin{lemma}[Simultaneous directional deficit]\label{lem:deficit}
Assume \eqref{eq:unsat}. For sufficiently large fixed $C$, suppose $U$
has a law on occupied level-$n$ origins satisfying
\begin{equation}\label{eq:heavy}
 \Ent(\cE_n U)+q\,\E\log M_n(\cE_n U)\ge -T_qn-e_n.
\end{equation}
There is $\gamma>0$ such that for every $\beta>0$, all $l\ge l_0(\beta)$
and then all $n\ge n_0(l,\beta,(e_j))$, the following holds uniformly
in $x,U$ satisfying \eqref{eq:heavy}. Choose $t$ uniformly from
$0,\ldots,n-l$ independently of $U$
and set $P=\cE_t U$. Except on a set of $(t,P)$ of probability at most
$\beta$, \emph{simultaneously} for every block $p$ and every line removed
there,
\begin{equation}\label{eq:deficit}
 \Ent(\cE_{t+l} U\mid P)-\Ent(\cE_{t+l}(\pi U)\mid P)
 \le(\chi_p-\gamma)l .
\end{equation}
In both terms the conditioning is on the full parent of $U$.
\end{lemma}

\begin{proof}
For a parent $P$ of positive selected mass, let $Q$ range over its
level-$(t+l)$ children. Put
\[
 p_Q=\PP(\cE_{t+l}U=Q\mid \cE_t U=P),\qquad
 r_Q=\frac{M_{t+l}(Q)}{M_t(P)} .
\]
The ratios need not sum to one. Let $W$ be the projected fine bin of
the origin of $Q$, and $s_W=\sum_{Q\mapsto W}r_Q$. We claim
\begin{align}
 \log\sum_Q r_Q^q&\le -T_q l+o(l),\label{eq:ratios}\\
 \log\sum_W s_W^q&\le [-T_q+(q-1)\chi_p-2\delta]l .\label{eq:grouped}
\end{align}
The errors are uniform. In parent mesh units let $D_0$ bound the
coordinate diameters of any translated tail in the split at $t$.
Choose $C$ and then $l$ so that
\[
 (C-1)(1-2e^{-l\min_p\chi_p})/2>D_0 .
\]
In coordinate block $p$ the margin from $CQ$ to the boundary of
$CP$ is at least $(C-1)(w_p(t)-w_p(t+l))/2$. Thus every translated
tail meeting any $CQ$ lies wholly in $CP$.
The total weight of the contributing prefixes is at most $M_t(P)$.
For one such tail the enlarged children have bounded overlap in the
original space. More precisely, for fixed constants $C_1,C_2$,
\begin{equation}\label{eq:overlap}
 \sum_{Q\mapsto W}\one_{CQ}(z)\le C_1\one_{C_2 W}(\pi z).
\end{equation}
Indeed, at $z$ only boundedly many full cells contribute, and the
projection of each enlargement stays within boundedly many mesh widths
of its projected origin. Rotations are confined to a common-speed block.
Thus the number of children in a fiber never multiplies the bound.
To see both moment bounds explicitly, write $\lambda_y$ for the
translated tail with prefix $y$ and $\alpha_y=\mu_{x,t}(\{y\})/M_t(P)$
on the contributing prefixes. Then $\sum_y\alpha_y\le1$,
$r_Q=\sum_y\alpha_y\lambda_y(CQ)$ and
\[
 s_W\le C_1\sum_y\alpha_y(\pi_*\lambda_y)(C_2 W).
\]
Apply Jensen's inequality, assigning any missing weight to zero.
Since $\pi$ commutes with the block scalings, rescaling each tail
gives
\[
 \sum_Q r_Q^q\ll Q_l(\mu_{T_*^t x}),\qquad
 \sum_W s_W^q\ll Q_l(\pi_*\mu_{T_*^t x}).
\]
Indeed the rescaled widths are comparable to $w_p(l)$, and each
enlarged grid has bounded overlap. Apply \eqref{eq:uniform} and
\eqref{eq:uniformproj}, absorbing fixed factors for large $l$.

Define the direction-independent quantity
\[
 J(P)=\Ent(p)+q\sum_Q p_Q\log r_Q .
\]
Only occupied children enter the expectation. The log-sum inequality
gives $J(P)\le\log\sum r_Q^q$. Under the selected law,
\[
 \E_p\log(s_W/r_Q)
 =\Ent_p(Q\mid W)+\E_W\KL\big(p_{Q\mid W}\,\Vert\, (r_Q/s_W)_{Q\mapsto W}\big).
\]
Here $\KL$ is relative entropy. Only the ratios within a given fiber
are normalized. The middle quantity below exceeds the left one by
$q$ times the expected relative entropy above.
\begin{equation}\label{eq:KL}
 J(P)+(q-1)\Ent_p(Q\mid W)
 \le\Ent_p(W)+q\,\E_p\log s_W
 \le\log\sum_W s_W^q .
\end{equation}
Replacing the projected origin by the actual projected point in the
entropy costs $O(1)$ by bounded adjacency in both directions.

It remains to bound $J(P)$ from below on one large set. Write
$m_t=\E\log M_t(\cE_tU)$. In any tiling by intervals of length $l$
with a chosen offset, include both possible shorter end intervals,
using the same definition of $J$ for their lengths. Summing the
expectations telescopes to
\[
 \Ent(\cE_nU)-\Ent(\cE_0U)+q(m_n-m_0)\ge -T_q n-e_n-O(1),
\]
since $m_0\le0$ and the support is bounded. Each end contribution
is bounded above by $O(l+1)$ by nesting of enlargements and the child
count. Write the right side of \eqref{eq:ratios} as
$-T_q l+\epsilon_l l$ with $\epsilon_l\downarrow0$ after taking a
majorant. The nonnegative slacks $-T_q l+\epsilon_l l-J(P)$ on full
intervals therefore sum in expectation to at most
$\epsilon_l n+e_n+O(l+1)$ in each tiling. There are $l$ offsets and
each full start occurs once. Dividing by the number of starts and
applying Markov's inequality gives
\[
 \PP_{t,P}\{J(P)<-T_q l-\delta l\}
 \le \frac{\epsilon_l n+e_n+O(l+1)}{\delta(n-l+1)} .
\]
Off this one set, \eqref{eq:grouped} and \eqref{eq:KL} give
$\Ent_p(Q\mid W)\le(\chi_p-\delta/(q-1))l$ for every projection.
The bounded change of projected labels gives \eqref{eq:deficit}
with $\gamma=\delta/(2(q-1))$ for large $l$. No union over lines
is involved.
\end{proof}

\subsection{Selection and two-point perturbations}
We prove \eqref{eq:flat} by contradiction. Fix $\sigma>0$ and the
support bound. Take failures with $\eta\downarrow0$ and $n\to\infty$,
and put $f=\mu_x^{(n)}$. Young's inequality and
\eqref{eq:uniform} give
\[
 \norm f_q^q=e^{-T_q n+o(n)},\qquad
 \norm{f*\nu}_q\ge e^{-o(n)}\norm f_q .
\]
We use the additive selection in Shmerkin
\cite[\S3.3, pp.~9--10, through (i)--(iii)]{Sh}. Here is the reduction
with the losses recorded. A fixed common dyadic shrinking and a
translation into the unit cube embed the two bounded supports in a
common dyadic grid of depth comparable to $n$. This preserves the
norm ratio and sumset cardinalities. For each fixed loss tolerance
one may round the depth up to a multiple of the fixed block length
in that proof, then take tolerances tending slowly to zero. Its
level selection (a)--(c) and asymmetric Balog--Szemer\'edi--Gowers
step (i)--(iii) give sets $A_1,B_1$ on which the respective weights
are constant within a factor two, with
\[
 \norm{f|_{A_1}}_q\ge e^{-o(n)}\norm f_q,\qquad \nu(B_1)\ge e^{-o(n)} .
\]
There are finite sets $X_0,H_0$ with
\[
 \begin{split}
 |H_0+H_0|&\le e^{o(n)}|H_0|,\\
 |A_1\cap(X_0+H_0)|&\ge e^{-o(n)}\max\{|A_1|,|X_0||H_0|\},\\
 |B_1\cap H_0|&\ge e^{-o(n)}|B_1|.
 \end{split}
\]
Take $A,B'$ to be these last two intersections, returned to the original
grid. Only the single sumset is needed. Its cardinality is bounded
using $X_0+H_0+H_0$ in the embedded grid. By H\"older's inequality
applied to $\nu(B')$,
\begin{equation}\label{eq:small}
 \log|A+B'|\le\log|A|+o(n),\qquad
 \log|B'|\ge \sigma n/(q-1)-o(n).
\end{equation}
Take $U,V$ independent and uniform on $A,B'$, respectively. Then
$\sum_{u\in A}f(u)^q\ge e^{-T_qn-o(n)}$. Since $M_n(\cE_n u)\ge f(u)$,
the factor-two property gives \eqref{eq:heavy} for some $e_n=o(n)$.
Indeed $\log|A|+q\,\E\log f(U)$ differs from
$\log\sum_{u\in A}f(u)^q$ by at most $q\log 2$.

In particular, for all but at most $\beta n$ starts $t$ in
$\{0,\ldots,n-l\}$ we have, simultaneously in $p,\pi$,
\begin{equation}\label{eq:avgdef}
 h_t-h_{t,\pi}\le(\chi_p-\gamma_0)l,\quad
 \begin{cases}
 h_t=\Ent(\cE_{t+l}U\mid\cE_t U),\\
 h_{t,\pi}=\Ent(\cE_{t+l}(\pi U)\mid\cE_t U).
 \end{cases}
\end{equation}
For $0<\beta<1$ apply Lemma~\ref{lem:deficit} with exceptional
fraction $\beta/4$. Markov's inequality leaves at most $\beta n$
starts where the bad parents have total $U$-mass exceeding $1/4$.
On any parent the difference is at most $\chi_p l+O(1)$, since the
preimage of a projected fine cell inside it meets at most
$O(e^{\chi_p l})$ full fine cells by covering in the lost direction.
At each remaining start, averaging over the full parents gives at
most $(\chi_p-3\gamma/4)l+O(1)$, simultaneously for all lines.
Take $\gamma_0=\gamma/2$ for $l$ sufficiently large and then $n$
sufficiently large.

Our entropy argument uses the two-point method of
\cite[\S\S2--3, especially Corollary 3.7]{RR} and
\cite[\S3.1]{Exact}. Compare the convolution powers in
\cite[Proposition 1.15]{Rap}. In \cite[Definition 1.4 and
Proposition 3.5]{RR} the hypothesis controls principal directions
at every start for every sufficiently large length. Here we only
have \eqref{eq:avgdef} for most starts at each chosen length, and
the useful line can depend on the pair. We give the argument for
these quantifiers.

\paragraph{Shifted grids.}
Use one vector $\Xi$ uniform on the unit cube, independent of all
variables, to shift every grid by the same amount. Write $Q_i^\Xi(Z)$
for the label in $\cE_i+\Xi$ and $\bar H_i(Z)=\Ent(Q_i^\Xi(Z)\mid \Xi)$.
Translation invariance of this average follows from the dyadic widths.
For a finitely supported $Y$ of law $\zeta$ independent of
$(U,\Xi)$ put
\[
 G_i(\zeta)=\bar H_i(U+Y)-\bar H_i(U)
           =\MI(Y,Q_i^\Xi(U+Y)\mid \Xi).
\]
Here $\MI$ denotes mutual information. The grids are nested, so
$G_i\ge0$ is nondecreasing in $i$.
For $j<i$, $G_i-G_j$ is concave in $\zeta$, since it is a conditional
entropy of the sum's fine label given its coarse label and the shift,
minus a constant. Also
\begin{equation}\label{eq:power}
 G_i(\zeta^{*k})\le kG_i(\zeta).
\end{equation}
Indeed take $Y_1,\ldots,Y_k$ with law $\zeta$, mutually independent
and independent of $(U,\Xi)$, and expand
the mutual information with their tuple by the chain rule. In each
term also reveal all later summands. Independence makes the added
information from these summands alone zero, and after conditioning
they translate the grid. Averaging the shift gives $G_i(\zeta)$ for
each resulting upper bound.

\paragraph{Many separated pairs.}
At level $i$, sample a cell with its $V$-mass, then draw $v,v'$
independently from the conditional law in that cell. The random law
$\zeta=(\delta_v+\delta_{v'})/2$ averages to the law of $V$ at each
$i$. Put $\delta_j=e^{\chi_j i}(v_j-v'_j)$ for block $j$, using vector
coordinates here. These displacements are uniformly bounded.
There are constants $\rho,c_*>0$ such that on at least $\rho n$
levels $0\le i<n$ the probability of $\max_j |\delta_j|\ge c_*$ is at
least $\rho$.

Indeed $\E\sum_j |\delta_j|^2$ is twice the mean trace $\tau_i$ of the
conditional covariance in the indicated units. Fix a large integer
$l_0$ and take $0<\xi<e^{-l_0\max_j\chi_j}/4$. The ball of radius $\xi$
about a conditional mean in those units meets at most $2^{\sum_p d_p}$
level-$(i+l_0)$ cells.
Chebyshev's inequality and the log descendant count give
\[
 \Ent(\cE_{i+l_0}V\mid\cE_i V)
 \le C_1+C_2(l_0+1)\tau_i/\xi^2 .
\]
Summing over starts through $n-l_0$ gives on the left
$l_0\Ent(\cE_n V)+O_{l_0}(1)$ by telescoping. Indeed $\Ent(\cE_0V)=O(1)$
and one step adds bounded entropy. Since $V$ is uniform on distinct
lattice points, $\Ent(\cE_n V)=\log|B'|$. Take
$l_0\sigma/(q-1)>2C_1$ in view of \eqref{eq:small}. This bounds
$n^{-1}\sum_{i\le n-l_0}\tau_i$ below by a positive constant.
Boundedness of the displacements now proves the assertion.

\paragraph{Gain from a separated pair.}
Order the blocks from fastest to slowest. Fix $\beta$ in
\eqref{eq:avgdef} smaller than $\rho$ divided by twice the number of
blocks. Start with $c_1=c_*$. For each block $p$ in order, after its
threshold $c_p>0$ is fixed, choose a sufficiently large length $l_p$
for \eqref{eq:avgdef} and the estimates below. Next choose an integer
$s_p>l_p$ sufficiently large, set $k_p=\lceil e^{2\chi_p s_p}\rceil$,
and impose sufficiently small positive upper bounds on the thresholds
of all slower blocks. Take the thresholds nonincreasing. All choices
are fixed before $n$ grows.

For a separated pair choose the slowest $p$ with $|\delta_p|\ge c_p$.
Set $w=s_p$, $k=k_p$, $l=l_p$ and $t=i-w$. Remove the levels where
any candidate $t$ is negative or exceptional in \eqref{eq:avgdef}
for its own length. At least $\rho n/2-O(1)$ of the indicated levels
remain. Let $Y$ be a sum of $k$ independent draws from this pair,
independent of $U$. After a known translation, in level-$t$ units
its blocks have the form
\begin{equation}\label{eq:bin}
 e^{-\chi_j w}\delta_j\, (Z-k/2),\qquad Z\sim{\rm Bin}(k,1/2).
\end{equation}
All blocks use the \emph{same} binomial. Rotate block $p$ so that
$\delta_p$ lies on one axis, and let $\pi$ drop this axis. For every $j\ne p$
require
\[
 \sqrt{k}\,e^{-\chi_jw}|\delta_j|\le e^{-\chi_j l}.
\]
Let $D'$ bound $|\delta_j|$. For each faster block choose $w$ large
enough that
$\sqrt{2}D'e^{-(\chi_j-\chi_p)w}\le e^{-\chi_j l}$.
For each slower $j$, impose
$c_j\le 2^{-1/2}e^{-\chi_j l-(\chi_p-\chi_j)w}$ at this stage.
These are finitely many positive upper bounds before $c_j$ is chosen.
They suffice since $\sqrt k\le\sqrt{2}e^{\chi_p w}$ and $|\delta_j|<c_j$
for slower $j$. In block $p$ the centered second moment in parent units is
bounded. Thus the entire coarse label of $Y$ and the projected fine
label of $\pi Y$ each have entropy $O(1)$, uniformly under translations.
Indeed each centered coordinate in its respective mesh units has
bounded second moment, so its integer label has bounded entropy by
comparison with probabilities proportional to $(1+|j|)^{-2}$ on $\Z$.

Write $Y_\parallel$ for the selected scalar component. Any interval
of one fine width in that direction has mass at most
\[
 C\big(e^{-\chi_p l}/c_p+k^{-1/2}\big).
\]
This follows by counting the atoms in the interval in \eqref{eq:bin}
and using the $O(k^{-1/2})$ maximal binomial probability. Its fine
entropy is at least $\chi_p l-O(1+|\log c_p|)$.

Let $P=\cE_t U$, and let $W$ and $L$ be respectively the projected
and scalar fine labels of $U+Y$ in the rotated frame. Given $P$ the
coarse sum has entropy $O(1)$ by the preceding moment bound. Condition
also on $P$, subtract that coarse entropy and use mutual covering at
the fine level. This gives
\[
 \Ent(\cE_{t+l}(U+Y)\mid\cE_t(U+Y))
 \ge \Ent(W\mid P)+\Ent(L\mid W,P)-O(1).
\]
The first term is at least $\Ent(W\mid P,Y)\ge h_{t,\pi}-O(1)$
by translation and independence. For the second,
\[
 \Ent(L\mid W,P)\ge \Ent(L\mid W,U)
 \ge \Ent(L\mid U)-\Ent(W\mid U).
\]
For fixed $U$ the projected label has entropy $O(1)$, and the scalar
label satisfies the interval estimate above. This accounts for the
dependence in \eqref{eq:bin}. We have proved
\[
 \Ent(\cE_{t+l}(U+Y)\mid\cE_t(U+Y))
 \ge h_{t,\pi}+\chi_p l-O(1+|\log c_p|).
\]
Translation of either endpoint grid changes its entropy by $O(1)$.
Using \eqref{eq:avgdef} and averaging shifts therefore gives
$G_{t+l}(\zeta^{*k})-G_t(\zeta^{*k})\ge\gamma_0 l/2$, by the choice
of $l_p$. The rotation and all bounded losses precede division by
$k$. Indeed, by \eqref{eq:power}, monotonicity and $t+l\le i$,
\[
 kG_i(\zeta)\ge G_i(\zeta^{*k})\ge
 G_{t+l}(\zeta^{*k})-G_t(\zeta^{*k}).
\]
Thus
\begin{equation}\label{eq:gainpair}
 G_i(\zeta)\ge\gamma_0 l_p/(2k_p)\ge a_*>0
\end{equation}
with $a_*$ the minimum over the finitely many blocks.

\paragraph{Returning to the whole perturbation.}
Choose a fixed integer $N>\max_p s_p$ last. At level $i-N$, revealing
$U$ in the mutual information gives the bound $\log 2$ times the
probability that a shifted boundary separates $U+v$ and $U+v'$.
For $i\ge N$ this bounds $G_{i-N}(\zeta)$ by
\[
 (\log 2)\sum_j
 \frac{\|v_j-v'_j\|_1}{w_j(i-N)}
 \ll e^{-N\min_j\chi_j},
\]
since the pair occupies one level-$i$ cell and the shift is uniform
modulo each coarse width. Make this less than $a_*/2$. Use concavity of
$G_i-G_{i-N}$ on the mixture of pairs at this very level. Every pair
has nonnegative increment, and on the retained levels at least a
$\rho$ fraction have increment at least $a_*/2$. For $\zeta_V$ the law
of $V$ we conclude
\[
 N G_n(\zeta_V)\ \ge\
 \sum_{i=N}^{n-1}\big(G_i(\zeta_V)-G_{i-N}(\zeta_V)\big)
 \ \ge\ c n
\]
for some $c>0$ and all large $n$. But both $U$ and $U+V$ are on the
level-$n$ lattice, whose points remain distinct in every shifted
level-$n$ grid. Thus $G_n(\zeta_V)\le\log|A+B'|-\log|A|=o(n)$,
contradicting \eqref{eq:small}. This proves \eqref{eq:flat}.

\subsection{Fine prefixes}
\begin{proof}[Conclusion of Theorem~\ref{th:driven}]
Take a phase with the typical full-law rate. For each fixed integer
$R>1$ we claim
\begin{equation}\label{eq:fine}
 Q_{Rn}(\mu_{x,n})=e^{-T_q n+o(n)} .
\end{equation}
Refinement and comparison at level $n$ give the upper bound.
If the sum were $\le e^{-(T_q+\eps)n}$ along a subsequence, group the
prefixes by level-$n$ cells of masses $p_j$. Subtract the cell
origin from each group and apply $B^{-n}$ to its conditional law,
obtaining a bounded-support probability $\rho_j$. With $l=(R-1)n$ and
$b_j=Q_l(\rho_j)$ we have
\[
 \sum_j p_j^q\asymp Q_n(\mu_x),\qquad
 \sum_j p_j^q b_j\ll e^{-(T_q+\eps)n}.
\]
Indeed the refined grids inside parents rescale to comparable grids.
The groups with $b_j>e^{-\eps n/2}$ have total $p_j^q$ at most
$O(e^{-(T_q+\eps/2)n})$. On them convexity bounds the fine sum after
convolution with the rescaled tail by $O(Q_l(\mu_{T_*^n x}))$ per
normalized group. On the others apply \eqref{eq:flat} at length $l$
with $\sigma=\eps/(2(R-1))$. Discretizing both laws before addition
changes moment sums only by bounded factors by bounded displacement.
Bounded overlap between groups now gives
\[
 Q_{Rn}(\mu_x)\ll
 e^{-(T_q+\eps/2)n-T_q l+o(n)}+
 e^{-T_q n+o(n)-(T_q+\eta)l}.
\]
This contradicts the typical rate and proves \eqref{eq:fine}.
We may increase a separation multiplier and use \eqref{eq:fine} for
all integers $R>1$ on a common set of full measure. Along the
separated subsequence the prefix sum
is exactly $\prod_{j<n}\norm{\Delta(T_*^jx)}_q^q$. Apply the ergodic
theorem to its bounded one-step logarithm to obtain \eqref{eq:symbol}.
\end{proof}

\section{Linear images of synchronized digit series}\label{sec:digits}

Here there are no potentials. Partition $E$ in two ways, into spatial
blocks $p$ and digit streams $H\in\cH$. Give the blocks distinct speeds
$a_p>0$ and the streams rates $\theta_H>0$ such that
\begin{equation}\label{eq:sync}
 a_{p(i)}=\ell_i\theta_{H(i)}.
\end{equation}
Under \eqref{eq:logs}, a stream meets a block in at most one coordinate.
Fix an integer $h\ge1$. At each step $j\ge1$ stream $H$ draws a vector
$D_H^{(j)}$ with a fixed law on $\prod_{i\in H}\{0,\ldots,b_i^h-1\}$.
The entire family $(D_H^{(j)})_{H\in\cH,\,j\ge1}$ is mutually
independent. Thus every finite list of distinct stream and step
pairs has product law, with the same law at every step of a given
stream. Within one vector the dependence is arbitrary. Define
\[
 X_i=\sum_{j\ge1} b_i^{-hj}D_i^{(j)},\qquad
 C X=\bigg(\sum_{i\in p} C_i X_i\bigg)_p
\]
for prescribed real column vectors $C_i$ in the Euclidean output of
block $p$. Use half-open rectangular grids $\mathcal R_K$ with
width $e^{-a_p K}$ in each output coordinate of block $p$.
For a discrete law $p'$ let
$\Ent_q(p')=(1-q)^{-1}\log\sum_z p'(z)^q$ for $1<q<\infty$,
$\Ent_1=\Ent$ and $\Ent_\infty=-\log\max_z p'(z)$.
Write $s_H(S)=h^{-1}\Ent_q(D^{(1)}_S)$ for the entropy of the
\emph{joint marginal} on $S\subseteq H$, with $s_H(\emp)=0$.

\begin{theorem}[Rectangular entropy]\label{th:digits}
Under \eqref{eq:logs}, \eqref{eq:sync} and the joint digit assumptions
above, for each fixed $1\le q\le\infty$,
\begin{align}
 \lim_{K\to\infty}K^{-1}\Ent_q(\mathcal R_K(CX))&=b_q(C),\label{eq:digit}\\
 b_q(C)&=\min_{J\subseteq E}\left\{
 \sum_p a_p\rank(C_i:i\in J\cap p)+
 \sum_H\theta_H s_H(H\smallset J)\right\}.\label{eq:b}
\end{align}
The convergence is uniform on compact families of maps with fixed
output dimensions and constant ranks of all column subsets in each block.
Bounded changes of mesh by constant factors do not affect the limit.
\end{theorem}

Thus a word on the complement of $J$ is paid for at its joint
entropy rate, while the columns in $J$ are paid for by their span.
This is a synchronized rectangular limit. For unequal speeds it gives
no general isotropic spectrum or formula for maps mixing the outputs
of distinct speeds.

Mutual independence matters even with one stream. For example, let
$b=2$, $h=\theta=1$ and use the identity map. Take independent fair
bits $U_1,U_2,\ldots$ and let digit $j$ be the parity of the $U_i$
at the nonzero binary places of $j$, numbering places from one.
Any two distinct digits are independent, since their two nonzero
coefficient vectors are distinct over $\mathbb F_2$. Yet the first
$n$ digits use only $1+\lfloor\log_2 n\rfloor$ bits. The support
therefore meets $O(n)$ cells at mesh $2^{-n}$, giving zero rate
for every order in the theorem. The single-digit expression
\eqref{eq:b} would give $\log 2$.

\begin{proof}[Entropy upper bound]
For each $H$ expose the digits on $H\smallset J$ through
$\lfloor\theta_H K/h\rfloor$ steps. The exposed word has entropy
$K\sum_H\theta_H s_H(H\smallset J)+O(1)$ by independence.
Given that word, the unexposed remainders on those coordinates are
$O_h(e^{-a_pK})$ in block $p$ by \eqref{eq:sync}. The rest lies in a
bounded piece of the span of the columns in $J\cap p$. The output
therefore meets at most
\[
 N=O_h\left(\exp\big(K\sum_p a_p\rank(C_i:i\in J\cap p)\big)\right)
\]
cells. For $1<q<\infty$ each word of mass $m_w$ contributes a
subprobability of moment sum at least $m_w^q N^{1-q}$. Adding these
lower bounds is valid since merging contributions only increases
the sum of powers. For Shannon entropy use the chain rule, and for
min-entropy use the most probable word. Minimize over $J$.
\end{proof}

\subsection{A phase model and separation}
Choose $\omega>0$ with $\xi_H=\omega\theta_H/h<1$ for every $H$,
avoiding the countably many values making an integer combination of
the $\xi_H$ a nonzero integer. On the closed subgroup of $\T^{\cH}$
generated by $\xi$ use translation by $\xi$. It is uniquely ergodic
with Haar measure by density, and each circle marginal is uniform.
There is no assumption of joint independence of the phases.

Use phase representatives $x_H\in[0,1)$. At each step draw a fresh
digit in stream $H$ just when $x_H+\xi_H\ge1$, using the phase
\emph{before} the wrap. Its contribution in coordinate $i\in H$
is $e^{h\ell_i x_H}D_i/b_i^h$, zero if there is no wrap. Apply $C$
to the vector of contributions and contract successive steps in block
$p$ by $e^{-\omega a_p}$. This is the model of Section~\ref{sec:driven},
with $\chi_p=\omega a_p$. Its digit law is almost everywhere continuous
by the uniform marginals. At step $j$ from initial phase $x$, counting
from zero, the contracted coefficient of a used digit equals
\[
 e^{h\ell_i x_H}(b_i^h)^{-1-\lfloor x_H+j\xi_H\rfloor}.
\]
The floors at successive wraps run through all nonnegative integers
in order. Thus phase zero gives exactly $CX$ and at other phases the
input coordinates have the indicated fixed multipliers.

\begin{lemma}\label{lem:sep}
For each fixed $C$, discard zero columns by taking the joint marginal
on surviving coordinates in each stream. Almost every phase gives
separation as in Theorem~\ref{th:driven}, even for words of raw
retained digits.
\end{lemma}

\begin{proof}
In each nonempty block fix a scalar functional nonzero on every
surviving column. A word difference through $n$ steps that differs
in a coordinate of this block gives after the scalar test
\begin{equation}\label{eq:phase}
 \sum_{i\in p} d_i e^{h\ell_i x_{H(i)}} .
\end{equation}
Here $d_i$ is the tested column times the difference of two
equal-length finite base-$b_i^h$ expansions. There are $e^{O(n)}$
possible tuples over all phases, and some $|d_i|\ge e^{-C_3n}$
by uniqueness and spacing of finite words. Include all such tuples
before subdividing any phase segment, irrespective of admissibility.

The identity component of a closed torus subgroup has rational tangent
space and finite index, by the integer character description of closed
subgroups. Every coordinate is nonzero on that tangent space, since
the corresponding circle projection is onto. Choose a rational vector
$v$ in it missing all coordinate kernels. Within the block the numbers
$h\ell_i v_{H(i)}$ are distinct by \eqref{eq:logs}. Average over
$x+tv\bmod1$ for $0\le t\le1$, using Haar invariance. For a fixed
tuple there are only boundedly many pieces between wraps. On each
piece \eqref{eq:phase} divided by $\max_i|d_i|$ is an exponential
polynomial with these distinct rates. If there are $k$ columns, the
maximum of its absolute derivatives of orders $0,\ldots,k-1$ is bounded
below uniformly at each point by Vandermonde inversion. Derivatives
through order $k$ are bounded, so a bounded subdivision suffices to
keep a single such derivative bounded away from zero on each interval.

For order $j\ge1$ a sublevel set of height $\epsilon$ and length $l$
contains $j+1$ points separated by at least $l/(2j+2)$. Divided
differences and the mean value theorem give $l^j\ll\epsilon$.
Order zero excludes small heights. This also handles a single column.
For sufficiently large $M$ the original height $e^{-Mn}$ thus gives
a summable exceptional measure even after the union over all tuples
and blocks. Borel--Cantelli and then a sufficiently large integer grid
multiplier $R$ give separation. In particular a collision at one
step would persist under identical continuations and so occurs only
on a null set. No separation at phase zero is used.
\end{proof}

\subsection{The rank induction}
\begin{proof}[Entropy lower bound in Theorem~\ref{th:digits}]
Take $1<q<\infty$. Work in the span of each block image, using
orthonormal coordinates. This changes grid sums by bounded factors.
Let $d(C)=T_q(C)/((q-1)\omega)$ for the phase model. Induct on total
image dimension to show $d(C)\ge b_q(C)$, the zero case being immediate.
Dropping one line in block $p$ decreases each expression in
\eqref{eq:b} by at most $a_p$. If $d(C)<b_q(C)$, induction would give
$d(C)<d(\pi C)+a_p$ for every such projection. These are exactly
\eqref{eq:unsat}. Lemma~\ref{lem:sep} and Theorem~\ref{th:driven}
then give
\[
 d(C)=\sum_H\theta_H s_H(\{i\in H:C_i\ne0\})\ge b_q(C),
\]
a contradiction. Indeed the streams drawing at a step are independent,
their wrap frequencies are $\omega\theta_H/h$, and their retained
atoms have no collisions almost everywhere. The final inequality uses
the set of killed columns as $J$.

Apply \eqref{eq:uniform} at phase zero with $n=\lfloor K/\omega\rfloor$.
For compact families as stated, $b_q(C)$ is constant, and every
strictly smaller target for the rate is uniform by the fixed-block
argument following \eqref{eq:uniform}. Separation was needed only for
each fixed map. This proves \eqref{eq:digit} for finite $q>1$.
Use $\Ent_1\ge\Ent_q$ as $q\downarrow1$ and
$(1-1/q)\Ent_q\le\Ent_\infty\le\Ent_q$ as $q\to\infty$.
The alphabets and the minimum are finite, so the lower bounds pass
to both endpoints, uniformly as asserted.
\end{proof}

For one spatial block all streams are singletons. In this case one
may replace Theorem~\ref{th:driven} in the induction by
\cite[Definitions 1.1, 1.7--1.8 and Theorem 1.9]{CS}.
Indeed the contraction is scalar, $\lambda=e^{-\omega a_p}$, and
the model dimension is $d(C)/a_p$. The strict inequalities in the
induction become unsaturation on lines. The proof of
Lemma~\ref{lem:sep} gives distances $\gg e^{-Mn}$ before binning,
hence the required separation by $\lambda^{Rn}$ for $R$ large.
This last implication uses distances, since distinct half-open cells
alone need not separate points by their width. The fixed-block
estimate still supplies uniformity in the map.

If every $k$ columns are independent in a rank-$k$ output with
$k\ge1$, write $x_i=\theta_{\{i\}}s_{\{i\}}(\{i\})\le a_p$.
Then \eqref{eq:b} reduces to $\min\{ka_p,\sum_i x_i\}$. Indeed sets
of size less than $k$ cost at least $\sum_i x_i$, and the others
cost at least $ka_p$. Compare the transverse formula in
\cite[Theorem 5.4]{CS}. We use only their Theorem~1.9 in the
alternative argument. In particular, (P1) in \cite[\S5, v1]{CS}
is printed with ratios of contractions. For $b_i^{-h}$ these
ratios are rational. We use ratios of \emph{logarithms} in
Lemma~\ref{lem:sep} and prove the required separation directly.

Returning to several blocks, if the entries in every stream are
themselves independent, the minimum
splits and the output laws factor across spatial blocks. For dependent
entries, a shared random digit can fill each separate output without
filling their product. The following example quantifies this effect.

\begin{example}[A shared ternary digit]\label{ex:shared}
Use bases $2,3,5,7,11$ in this order, $h=3$, and outputs
\[
 (X_1+X_4,X_2+X_4)\quad\text{at speed }a=\log7,\qquad
 X_3+X_5\quad\text{at speed }b=\log11 .
\]
Coordinates $1,2,3$ have separate uniform digits on the first
$7,22,85$ symbols respectively. In stream $\{4,5\}$ both digits equal
one uniform symbol from $\{0,1,2\}$. This stream has rate one. Use
\eqref{eq:sync} for the other rates and the independence of the theorem.
For all orders the private contributions and shared contribution are
\[
 x_1=\frac{a\log7}{\log8},\qquad x_2=\frac{a\log22}{\log27},\qquad
 x_3=\frac{b\log85}{\log125},\qquad z=\frac{\log3}{3}.
\]
Put $D_1=2a-x_1-x_2$, $D_2=b-x_3$. Each deficit is less than $z$
and $D_1+D_2>z$. For instance $0.245<D_1<0.247$,
$0.191<D_2<0.193$ and $0.366<z<0.367$. These bounds follow by
extracting powers of two and using the first ten terms of
$\log t=2\sum_{j\ge0}v^{2j+1}/(2j+1)$, $v=(t-1)/(t+1)$,
for $1\le t\le2$, with tail bounded by $2v^{21}/(21(1-v^2))$.

In \eqref{eq:b}, without the common column in a block's rank term
the cheapest private cost is the sum of its $x_i$'s, since the private
columns are independent and $x_i$ is below the speed. With that column
in the rank term the cheapest cost is the block capacity. In the plane,
adding either private column gives rank two, and taking just the common
column costs $a+x_1+x_2>2a$. The scalar block is immediate.
The cost $z$ remains unless \emph{both} common columns are in the rank
term. Indeed, every nonempty marginal of that stream has entropy
$\log 3$. For either block alone the rate is its capacity less
$[D_j-z]_+$, hence equals capacity. Jointly, paying for just one
common column by rank raises the cost by the corresponding $D_j$
while retaining $z$. The rate is therefore
\[
 \min\{x_1+x_2+x_3+z,\,2a+b\}
 =2a+b-(D_1+D_2-z)<2a+b .
\]
The shared digit leaves a deficit of $D_1+D_2-z$, about $0.07120$
nats per unit $K$. Replacing the two copies by independent ternary
digits would leave both marginal rates unchanged and remove this
joint deficit.
\end{example}

\section{From rectangular mass to pressure}\label{sec:upper}

Here $a_p$ denotes a block speed, while $a_i$ denotes a strip exponent.
First we work without strips. We keep
equal physical widths in one linear map and equal release times in
one probability density.

\subsection{An integral at a fixed set of speeds}
Use the two partitions and speeds of \eqref{eq:sync} on the rows
currently being integrated. In this lemma $E$ denotes just those
rows. Each stream $H$ lies in an original group $g$ and has a specified
preceding set $E_H\subseteq g\smallset H$, possibly including rows
outside $E$. Use the full original group for $R_{H,N}$ in
Section~\ref{sec:basic} with $S=E_H$ and for the pressures in
\[
 f_H(I)=P_g(E_H\cup I)-P_g(E_H)\qquad(I\subseteq H).
\]
For $i\in p$ let $B_i$ be linear forms on a parameter space specific
to $p$, allowing zero forms and zero-dimensional parameter spaces.
Let $r_p(I)$ be the rank of the indicated forms in block $p$. Define
\begin{equation}\label{eq:h}
 \Psi(J)=\sum_H\theta_H f_H(J\cap H)-\sum_p a_p r_p(J\cap p).
\end{equation}

\begin{lemma}\label{lem:block}
For $N_H=\theta_H K+O(1)$, uniformly over bounded length errors, fixed
bounds on the side lengths of the parameter boxes $Q$ and
$\gamma_i$ in a fixed compact subinterval of $(0,\infty)$,
\begin{equation}\label{eq:localint}
 \int_Q\prod_H R_{H,N_H}
 \big(0,(\gamma_i B_i z_{p(i)})_{i\in H}\big)\,dz
 \le \exp\left(K\max_{J\subseteq E}\Psi(J)+o(K)\right).
\end{equation}
\end{lemma}

\begin{proof}
Fix a large digit depth $h$. In each stream use the joint law of the
depth-$h$ cylinder indices under $R_{H,h}(0,\cdot)$. Take independent
repetitions in each stream and independence across streams. This is
an auxiliary digit measure built from a product of functions. No
independence of the observed paths is required. For $I\subseteq H$ the
maximal marginal density is $Z_{E_H\cup I,h}/Z_{E_H,h}$. Multiplying
by the cylinder volume and using \eqref{eq:concat} gives
\begin{equation}\label{eq:digitcap}
 s_H(I)\ge\sum_{i\in I}\ell_i-f_H(I)-O(1/h)
\end{equation}
even for min-entropy.

Split each coordinate into cylinders of $\lfloor N_H/h\rfloor$
complete digits of depth $h$. On a product box $Q'$ so obtained the
product of densities at the angular input is bounded by
\begin{equation}\label{eq:cylinder}
 \exp(O(K/h+h))\,m(Q')/|Q'|,
\end{equation}
where $m(Q')$ is the probability of its prefix under the auxiliary
digit law and $|Q'|$ is volume. Indeed \eqref{eq:concat} at preceding
input zero and bounded distortion cost $O(1)$ in log per complete
digit. The incomplete segments cost $O(h)$. The constants in this
error are independent of $h,K$. One can count half-open cylinder
labels, keeping their closed boxes for covering.

Let $V_p$ be the image of $z_p\mapsto(\gamma_i B_i z_p)_{i\in p}$
and put $r_p^*=r_p(p)$, $k_p=|p|-r_p^*$. Take $C_p$ to be orthogonal
projection to $V_p^\perp$. For $I\subseteq p$,
\begin{equation}\label{eq:dual}
 \rank(C_i:i\in I)=|I|-r_p^*+r_p(p\smallset I),
\end{equation}
since the kernel on the coordinate plane supported on $I$ is its
intersection with $V_p$. The normal projections form a compact family
with these ranks, as positive scalings preserve all form ranks. For
each $J$ write $I=E\smallset J$. By \eqref{eq:dual} the rank term
in \eqref{eq:b} is
\[
 \sum_p a_p\big(k_p-|I\cap p|+r_p(I\cap p)\big).
\]
By \eqref{eq:digitcap} on the joint marginal $I\cap H$ and
\eqref{eq:sync}, the entropy term is at least
\[
 \sum_p a_p |I\cap p|-\sum_H\theta_H f_H(I\cap H)-O(1/h).
\]
Adding and minimizing gives
\begin{equation}\label{eq:cancel}
 b_\infty(C)\ge \sum_p a_pk_p-\max_I\Psi(I)-O(1/h).
\end{equation}

For fixed $h$ the cylinder side lengths in $p$ are comparable to
$e^{-a_pK}$, with $h$-dependent constants. Only boundedly many integer
translates enter the reduction modulo one on a bounded-size box. For
one translate, the preimage of a cylinder box has volume at most
$O_h(\exp(-K\sum_p a_p r_p^*))$ by choosing independent minors and
integrating remaining variables over bounded lengths. Every box meeting
the image has its whole projection in a bounded enlargement, depending
on $h$, of one rectangular cell about the projected translate. Hence
the sum of its prefix masses over all meeting boxes is at most
$\exp(-K b_\infty(C)+o_h(K))$ by Theorem~\ref{th:digits}. Indeed every
continuation of each counted prefix projects into this same tube.

Dividing the preimage estimate by $|Q'|$ leaves the complementary
factor $\exp(K\sum_p a_p k_p+O(h))$. Substitution in
\eqref{eq:cylinder} and \eqref{eq:cancel} proves the bound on taking
$K\to\infty$ first and then $h\to\infty$. The min-entropy theorem
itself took the long-scale limit before sending $q\to\infty$.
\end{proof}

A useful reduction in this lemma is to pin a vanishing $B_i$ at once.
Factoring off its marginal at zero adds $\theta_H f_H(\{i\})$ to
the exponent and moves $i$ into the preceding set. In \eqref{eq:h}
one may include $i$ for free. Conversely, if $B_i$ is independent of
the other forms in its block, integrate on a private parameter axis
and cover its bounded range by periods, taking the marginal on the
remaining coordinates. In \eqref{eq:h} one may omit $i$ since its
gain is at most $\theta_H\ell_i=a_p$ and its rank cost is $a_p$.
If no stream links different blocks after these reductions, only
the single-speed estimate is needed in each block.

\subsection{An upper estimate for trial widths}
Choose any fixed $\alpha_i>0$. Its distinct values are the speeds
$a_p$ of the spatial blocks $p=\{i:\alpha_i=a_p\}$. Choose parameter
coordinates by the decreasing-$\alpha$ greedy basis, extending to a
basis of all linear forms. The unused parameter directions occur in
no row and cost a bounded factor on an outer box. Each row in $p$
uses basis coordinates only at speeds $\ge a_p$. Let $B_i$ be its
restriction to those of speed exactly $a_p$. Thus for $I\subseteq p$,
\begin{equation}\label{eq:contract}
 r_p(I)=r(F_p\cup I)-r(F_p),\qquad F_p=\{i:\alpha_i>a_p\}.
\end{equation}
All faster rows are contracted, including any that have finished
their observations. Some $B_i$ may vanish.

Within each group order the rows by \emph{decreasing}
$\alpha_i/\ell_i$. A whole tie is one stream $H$, with common value
$\theta_H$ and strict predecessors $E_H$ in the group. Use these
$E_H$ and \eqref{eq:contract} in \eqref{eq:h}. Write
$I(s)=\bigcup_{H:\,s\theta_H<d_{g(H)}} H$.
We claim that the unrestricted upper exponent, even under angular
translations, is at most
\begin{equation}\label{eq:clock}
 P_*+\int_0^\infty\max_{J\subseteq I(s)}\Psi(J)\,ds .
\end{equation}

To prove this, write $z_i(x)=A_ix+y_i\bmod 1$, with arbitrary initial
translations. At clock value $b\ge0$ put
\[
 j_H(b)=\min\{\lfloor nd_{g(H)}\rfloor,\lfloor\theta_H b\rfloor\},
 \qquad U_b(x)=\prod_H R_{H,j_H(b)}(z_{E_H}(x),z_H(x)).
\]
This product starts at one. At the end it telescopes within each group
to its full weight divided by the unpinned partition function. On a
rectangle of side $e^{-a_p b}$ in each selected basis coordinate of
block $p$, the log oscillation of $U_b$ is bounded. Indeed the variation
of a retained row $l$ is $O(e^{-\alpha_l b})$ and
$\ell_l j_H(b)\le\alpha_l b$ whenever $l\in E_H\cup H$.
This argument includes completed factors.

Split the clock at the positive completion times $nd_{g(H)}/\theta_H$.
Subdivide each resulting band into intervals $[b,b+K]$ of lengths
between $\sqrt n$ and $2\sqrt n$, possible for all large $n$ with the
trial vector fixed. An active factor in $U_{b+K}/U_b$ is, up to bounded
ratios by \eqref{eq:concat}, its density of length
$N_H=j_H(b+K)-j_H(b)=\theta_H K+O(1)$ at the arguments advanced by
$j_H(b)$. On the original rectangle freeze the strict predecessors at
the center. The log error for $l\in E_H$ is
\begin{equation}\label{eq:freeze}
 O\left(\exp\{-(\alpha_l-\ell_l\theta_H)b+\ell_l\theta_H K\}\right).
\end{equation}
For $i\in H$ freeze just the contribution of each basis coordinate
with speed $a_{p'}>\alpha_i$. Its error has the same form with gap
$a_{p'}-\alpha_i$ and last term $\alpha_i K$. All gaps used are
strict. Thus for $b\ge C\sqrt n$ these errors are bounded for a fixed
large $C$. The earlier intervals cost $O(\sqrt n)$ in total log by
the crude bound on length-$N_H$ factors. No uniformity in a vanishing
gap is required.

Rescale the rectangle about its center to a unit box. The unfrozen
arguments are $y'_i+\gamma_i B_i z_{p(i)}$ with new shifts and
$\gamma_i=e^{\ell_i j_H(b)-\alpha_i b}\in[b_i^{-1},1]$ for active
rows. Only now majorize the box indicator by a constant times a centered
product tent of fixed support. Expand the frozen densities in absolutely
convergent Fourier series. The Fourier transform of the tent is
nonnegative. Taking absolute values term by term and applying
\eqref{eq:fourier} to the \emph{whole} test character of each $H$
bounds this integral by the tent integral with all shifts and preceding
inputs zero. Enlarge to the fixed supporting box and apply
Lemma~\ref{lem:block} to the active streams, retaining the original
$B_i$ and $E_H$. Thus the rank on any active subset is still taken
modulo \emph{all} of $F_p$ in \eqref{eq:contract}, even if some
basis directions no longer carry an active factor.

The bounded oscillation of $\log U_b$ allows its supremum to be
replaced by a constant times its mean. Thus the integral of $U_{b+K}$
on the rectangle is at most its $U_b$ integral times
\[
 \exp\left(K\max_{J\subseteq I(b/n)}\Psi(J)+o(K)\right)
\]
outside the initial intervals just charged. To iterate, start at the
finest interval and cover the current outer box by disjoint-interior
rectangles meeting it, enlarging each side by at most twice the
corresponding mesh. Descend to the next interval. The sum of these
enlargements is bounded since each speed is positive and successive
starts differ by at least $\sqrt n$. At the end $U_0=1$. The errors
sum to $o(n)$ since only finitely many active families occur. Restoring
the partition functions gives \eqref{eq:clock}.

\subsection{Choosing the trial widths}
For $\eps>0$ choose $\alpha$ maximizing
$D(\alpha)+\eps\sum_i\log\alpha_i$ on the capped box $\cU$.
It exists and is strictly positive. The tie structure of this fixed
vector is used in \eqref{eq:clock}. Telescoping in both orders gives
$D(\alpha)=P_*+\Psi(E)$. Two one-sided variations suffice.

For $J\subseteq E$ decrease all $\alpha_i$ outside $J$ proportionally,
at velocity $-\alpha_i$. In each tie the stationary rows come first.
The derivative of the pressure part is
$\sum_H\theta_H(f_H(J\cap H)-f_H(H))$ and that of the negative cost is
$\sum_p a_p(r_p(p)-r_p(J\cap p))$. Optimality gives
\begin{equation}\label{eq:down}
 \Psi(J)\le \Psi(E)+\eps |E\smallset J|.
\end{equation}
Conversely, if all rows in $J$ are strictly below their caps, increase
just these entries at velocity $\alpha_i$. They now come first in
every tie. The derivative of $D$ is $\Psi(J)$, whence
\begin{equation}\label{eq:up}
 \Psi(J)\le-\eps |J|.
\end{equation}
For $s<1$ all rows are active, and for $s>1$ only strictly uncapped
rows can be active. Hence \eqref{eq:down} and \eqref{eq:up} bound
\eqref{eq:clock} by $D(\alpha)+\eps |E|\le\max_{\cU} D+\eps |E|$.
Sending $\eps\downarrow0$ after the large-$n$ limit proves the
unrestricted upper bound.

\subsection{Strips and additional forms}\label{sub:strips}
For every $a_i>0$ add a singleton group with the same row $A_i$,
base $b'_i$ a fresh prime avoiding all original prime factors and all
other new primes, duration $a_i/\ell'_i$ with $\ell'_i=\log b'_i$,
and potential $R(\cos(2\pi z)-1)$. These bases preserve \eqref{eq:logs}.
On the strips, a geometric sum bounds the added weight below by
$e^{-O(R)}$ independently of $n$. Keep the new angles untranslated
even when the original ones are translated. The unrestricted upper
bound for the enlarged system therefore applies at fixed $R$.

At new widths $0\le v_i\le a_i$ the rank cost becomes $c(u\vee v)$,
putting $v_i=0$ for absent duplicates. By \eqref{eq:large} the new
pressure contribution tends uniformly as $R\to\infty$ to
$-\sum_i(a_i-v_i)$. The independent-set formula \eqref{eq:greedy}
and monotonicity \eqref{eq:cap} give
\[
 \cP(u)-c(u\vee v)-\sum_i(a_i-v_i)
 \le \cP(u)-c(u\vee a)\le D(u\vee a).
\]
This proves the upper bound in \eqref{eq:main}. More generally one
may impose strips on any extra real forms with fixed nonnegative
exponents. Include these forms in the rank integral at their prescribed
exponents. The same construction gives the upper bound since raising
their widths increases rank cost by at most the sum of the increases.
For the lower bound include them in the greedy basis and in the tent.
Equivalently they can be added as unused rows with caps at the positive
prescribed exponents.

Finally changing the potentials by sup-norm errors $\epsilon_g$
changes the limiting upper and lower exponents and the variational
value by at most $\sum_g d_g\epsilon_g$. The pinned limits for the
uniform closure exist by the same argument. This completes the proof
of Theorem~\ref{th:main}.

\section{When a single order suffices}\label{sec:order}

In this section all durations are one. Pin zero rows first. Order the
remaining rows by increasing $\ell_i$ within each group and denote
the corresponding chain gains in \eqref{eq:chain} by $g_i$. Write
$w_i=g_i/\ell_i$ and
\[
 B(u)=P_*+\sum_i w_i u_i-c(u),\qquad
 I(v)=\{i:\ell_i>v\},\qquad h_0(J)=\sum_{i\in J}w_i-r(J).
\]
We have $D\le B$. In fact
\begin{equation}\label{eq:single}
 \max_{\cU}B=P_*+\int_0^\infty\max_{J\subseteq I(v)}h_0(J)\,dv .
\end{equation}
One inequality follows by integration. For the other, $h_0$ is
supermodular and the largest maximizing sets exist by union closure.
As $I(v)$ shrinks these largest sets decrease. For two successive
maximizers, the union is feasible earlier and the intersection later.
Supermodularity forces equality in both optimality comparisons, hence
inclusion by maximality. The nested sets are the upper level sets of
a feasible vector up to endpoints.

This upper bound has a direct proof using only scalar contraction
theory. Take all $\alpha_i=1$ in the trial estimate
\eqref{eq:clock}, which did not require caps. There is one spatial
speed, the time ties are singletons within each group, and
$\Psi=h_0$. Thus only the one-speed case of Theorem~\ref{th:digits}
is needed. The same argument works for arbitrary durations on replacing
$I(v)$ by $\{i:L_i>v\}$. Applying the duplicate construction of
Section~\ref{sub:strips} to this bound gives the constrained upper
bound $\max_{u\ge a}B(u)$ in the capped box, since singleton groups
leave the original chain gains unchanged. This identifies the extent
to which the following conclusions can be obtained independently of
the several-speed flattening theorem.

\begin{theorem}[Circuit criterion]\label{th:circuit}
For the fixed partition and nonzero rows, the unrestricted pressure
equals \eqref{eq:single} for every choice of finite positive cosine
polynomials in the groups if and only if the following holds. For
each minimal dependent set of rows $C$ and each $j\in C$, the span
of $C$ contains every row $i$ earlier than $j$ in its group.
In particular separate one-coordinate observations always give equality.
\end{theorem}

In matroid terminology these minimal dependent sets are circuits.
A flat contains all rows in its span, and a cyclic flat is a flat
which is a union of circuits. Equivalently every cyclic flat meets
each group in a prefix in the prescribed order. Indeed the closure of
a circuit is cyclic, since each added row forms a circuit with a subset
of the original one. Conversely each element in a cyclic flat belongs
to a circuit in that flat. For one group this imposes a prescribed
order on the chain of cyclic flats, compare the nested matroid
criterion of Bonin and de Mier \cite[Lemma 2.2]{BM}.

\begin{proof}[Sufficiency]
Omit unused rows. This leaves the value of \eqref{eq:single} unchanged
since removing zero weights cannot increase rank cost, and the
circuit condition persists under restriction. For the remaining rows
$0<w_i<1$ by Section~\ref{sub:thermo}. A maximizing $J\subseteq I(v)$
contains every active row in its span, since adding one gains positive
weight at no cost. It has no coloop, i.e., no row independent of the
other rows of $J$, since deleting such a row saves one at a loss less
than one. Thus each member belongs to a circuit in $J$.

By hypothesis, if $j\in J$ then each earlier active row of its group
also belongs to $J$. In fact, for \emph{every} maximizer $u$ of $B$,
its sets $\{i:u_i>v\}$ maximize $h_0$ over subsets of $I(v)$ for
almost every $v$, by equality after integrating in \eqref{eq:single}.
Thus $u_i\ge\min(\ell_i,u_j)$ for $i$ earlier than $j$ in the same
group. Hence $u_i/\ell_i\ge u_j/\ell_j$, and \eqref{eq:chain} gives
$D(u)=B(u)$. This time order also gives equality at the same $u$
for every other choice of coefficients in the positive class on
these rows. The tent lower bound proves sufficiency.
\end{proof}

\begin{proof}[Necessity and the size of a gap]
Suppose a circuit $C$ contains $j$ and an earlier row $i$ of its group
lies outside $\spanr C$. Use only these rows, with the sum of group
potentials
\[
 s\sum_{k\in C}\cos(2\pi z_k)+\epsilon\cos(2\pi(z_i+z_j)).
\]
Let $p_k(s)$ be the normalized one-coordinate pressure of
$s\cos(2\pi z_k)$ in base $b_k$ and let $H(s,\epsilon)$ be the
two-coordinate product pressure of the terms involving $i,j$.
Put $a_k=s-p_k(s)$ for $k\ne j$ in $C$. The chain gain at $j$ and
the gain while leaving $i$ free are respectively
\[
 a_j^{\rm chain}=s+\epsilon-p_j(s+\epsilon),\qquad
 a_j^{\rm free}=s+p_i(\epsilon)-H(s,\epsilon).
\]
The row $i$ is independent of the circuit span. In either objective
its width optimizes at zero, since each unit costs one and gains
strictly less. With $i$ free the circuit gains are additive. Every
proper subset of a circuit is independent, so only the entire circuit
can earn positive surplus, and only until its shortest cap. Writing
$\ell_C=\min_{k\in C}\ell_k$, both values are therefore
\begin{equation}\label{eq:gap}
 P_*+\ell_C\left[\sum_{k\in C\smallset\{j\}}\frac{a_k}{\ell_k}
       +\frac{a_j^{\bullet}}{\ell_j}-(|C|-1)\right]_+,
\end{equation}
with the chain and free gains, respectively. To verify the free
value using only the one-speed estimate, take $A_i x$ as a parameter
coordinate on a bounded outer box, with the remaining coordinates
chosen so the circuit ignores this axis. Cover its range by boundedly
many periods. In the group $g$ containing $i$ this gives the weight
$M_{g\smallset\{i\},n}$ up to an upper constant. The one-speed
product $U_b$ now runs through the remaining rows, omitting $i$
from every preceding set. It telescopes in $g$ to this marginal
divided by $Z_{\emp,n}$, and \eqref{eq:concat} and \eqref{eq:fourier}
hold for these same ratios. The gain at $j$ is consequently
$a_j^{\rm free}$. The lower tent leaves $i$ free throughout.

Fix $s$ large enough that the bracket is positive at $\epsilon=0$,
using \eqref{eq:large}. There the gains agree. Their derivatives in
$\epsilon$ are $1-p_j'(s)>0$ and zero, respectively. Indeed at zero
coupling the $i$-angle is Haar and independent in the product
equilibrium, so both response terms in the free gain vanish.
Strict inequality for the chain response follows from full support.
Analyticity gives the excess of the chain bound over the pressure as
\[
 \epsilon\,\frac{\ell_C}{\ell_j}(1-p_j'(s))+O(\epsilon^2)>0
\]
for small positive $\epsilon$. For bases $(2,3,5)$ with rows $(x,y,y)$
one can take $i=1$, $j=2$ (base $3$) and $C=\{2,3\}$.
\end{proof}

\subsection{A tie with no coloop}
Consider rows $(x,y,x,y)$ in bases $(2,3,5,7)$. In this example
subscripts denote bases. Take the two slow terms separately and
the fast pair in one group, with total potential
\[
 s_2\cos(2\pi z_2)+s_3\cos(2\pi z_3)+e\cos(2\pi(z_5+z_7)),
 \qquad e=1/10.
\]
Let $p_b$ denote the single-base cosine pressure and $H$ the product
pressure of the fast pair. Their individual pin gains and extra joint
gain are
\[
 f_5=p_7(e)-H,\qquad f_7=p_5(e)-H,\qquad
 \kappa=e-p_5(e)-p_7(e)+H .
\]
Jensen gives $H\ge0$. Averaging $\exp(e\cos(2\pi z))$ over the uniform
inverse branches of multiplication by $b$ gives at most $\cosh e$,
by the chord bound on $[-1,1]$ and the zero mean of the cosine over
the branches. Iteration gives $p_b(e)\le\log\cosh e\le e^2/2$.
Thus $\kappa\ge0.09$. Also $0\le f_c$ and $f_c+\kappa\le e$.

Choose $s_b>0$ for $(b,c)=(2,5),(3,7)$ to satisfy
\[
 \left(1-\frac{s_b-p_b(s_b)}{\log b}\right)\log c
 = f_c+\frac25\kappa .
\]
This is possible by the endpoints in Section~\ref{sub:thermo}.
In each parallel pair raise the smaller width for free up to the
larger width or its cap. Beyond the slow cap the fast coordinate
alone pays one per unit and earns less than one even with the entire
extra gain. Hence optimize at common widths $t\log5,r\log7$ in the
two directions, with
\[
 0\le t\le A=\log2/\log5,\qquad 0\le r\le B=\log3/\log7,\qquad A<B .
\]
For example $A<1/2<B$ follows by squaring the smaller bases.
By \eqref{eq:main} the pressure surplus over $P_*$ is the maximum of
\[
 \kappa\big(\min(t,r)-2(t+r)/5\big).
\]
Lower the larger fraction to the smaller and then increase both.
The winning fractions are $t=r=A$, giving $\kappa A/5$.
The second physical width $A\log7$ is strictly between $\log2$
and $\log3$. Each pure chain assignment replaces the minimum by
$t$ or $r$, giving maxima $3\kappa A/5$ and $3\kappa B/5$. Even the
smaller is three times the true surplus. A fractional assignment
$3t/5+2r/5$ in place of the minimum gives the correct maximum.

More generally \eqref{eq:chain} and the compact convex minimax theorem
\cite[p.~174]{Sion} allow minimization over convex combinations of
chain vectors \emph{outside} the width maximum, since the payoff is
affine in that combination and concave in $u$. Averaging bounds already
maximized for individual orders can give a strictly larger value,
as the example shows. The analytic estimate \eqref{eq:clock} is what
permits simultaneous ties in the integral.

\section{Strict transitions}\label{sec:corners}

\subsection{Every used pin has positive derivative}
Strict increase of an analytic function by itself allows isolated
zeros of its derivative. For arbitrary row dependencies we need a
pointwise assertion.

\begin{prop}\label{prop:strict}
For a finite positive cosine ray $sG$, any preceding pins $S$ and
any used $i\notin S$ in that group,
\[
 \frac{d}{ds}\big(P(S\cup\{i\},sG)-P(S,sG)\big)>0
 \qquad(0<s<\infty).
\]
\end{prop}

\begin{proof}
Incorporate $S$ first and use $G,T$ for the remaining system.
Let $\nu_n$ be the law proportional to $\exp(s S_nG)$ against product
Haar and $\nu_n^*$ its counterpart with $i$ pinned. Convexity and
convergence of the finite log pressures imply convergence of derivatives
at every differentiability point, by bounding between difference
quotients. Thus the proposed derivative is the limit of the differences
of the means of $S_nG/n$ under $\nu_n^*$ and $\nu_n$.
Each character at each time has nonnegative difference by the
one-field argument of Section~\ref{sec:basic}.

Choose a positive term with frequency $k$ using $i$, let $h$ be the
size of its surviving support, and put
$\chi_r(z)=\cos(2\pi k\cdot T^rz)$ for $0\le r<h$.
If the derivative were zero, averaging consecutive windows of length
$h$ would give $j_n\le n-h$ such that all $h$ differences for
$\chi_r\circ T^{j_n}$ tend to zero. Take a weak subsequential limit
$\nu$ of $(T^{j_n})_*\nu_n$. It has full support. In fact splitting
into inverse cylinders at depth $j_n$ as in \eqref{eq:concat} shows
that the pushforward is comparable, with uniform constants, to
$\nu_{n-j_n}$. Each fixed cylinder has uniformly positive mass for
these latter laws by splitting at its fixed depth, with the finitely
many shorter lengths included separately. A closed subcylinder inside
each open set proves the claim for the limit.

The integer matrix from Section~\ref{sub:thermo} supplies a nonzero
integer $L$ (its determinant suffices) for which
\[
 \chi_0=\cdots=\chi_{h-1}=1\quad\Longrightarrow\quad
 B(z):=\cos(2\pi Lz_i)=1 .
\]
Add a field $tB\circ T^{j_n}$, $t\ge0$, to the original weight.
Every selected mean lies between its old and its pinned value by
Lemma~\ref{lem:comparison}, adding the initial pinning field last.
At the pin the new field is constant. In the limit reweighting $\nu$
by $\exp(tB)$ therefore leaves every $\chi_r$ mean unchanged.
Differentiating at zero gives $\Cov_\nu(\chi_r,B)=0$.

These zero covariances persist if the $h$ selected coefficients are
separately reduced by small amounts. Indeed in finite volume
\emph{twice the squared partition function times the covariance}
has nonnegative Taylor coefficients by Lemma~\ref{lem:comparison}.
Reducing just these interaction strengths decreases this numerator
weakly, and changes the partition function by a bounded factor,
independent of $n$. Passing to the weak limit with the continuous
bounded reweighting proves the assertion.

The mean of $B$ under reweighting by $\exp(\sum_{r<h} t_r\chi_r)$
therefore has all partial derivatives zero on an open box of small
negative $t_r$. It is real analytic on $\R^h$, so it is constant.
Sending all $t_r$ equally to infinity concentrates the law on the
common maximum set, by full support and compactness. The mean tends
to one, impossible for the original full-support law. This proves
strict positivity.
\end{proof}

\subsection{Ordering the optimizers}
For unrestricted scalar rays, with zero and unused rows removed as
in Section~\ref{sec:main}, write $D_s(u)$ for \eqref{eq:D}.
This argument allows several groups on the same ray. At fixed strength
the maximizers are closed under meet and join by supermodularity.
For $u<v$ in the coordinatewise order (comparable and distinct),
$D_s(v)-D_s(u)$ has strictly positive derivative for $s>0$. Indeed
at each time level telescope the added pins and apply
Proposition~\ref{prop:strict}. A positive measure of levels gains a pin.

If $x,y$ maximize at $0<s<t$, respectively, then
\[
 D_s(x\vee y)-D_s(y)\ge D_s(x)-D_s(x\wedge y)\ge0 .
\]
Unless $x\le y$ the left difference becomes strictly positive at $t$,
a contradiction. Thus \emph{every} earlier optimizer is below every
later one. The deletions matter here, since an unused parallel row
can vary freely below the width of a used one.

The fixed subdivision of Section~\ref{sec:main} has finitely many
vertices. At a strength with distinct optimizers there are distinct
least and greatest ones by compactness and lattice closure. Their
radial derivatives differ strictly, so the maximum has a strict
upward corner, by comparison on either side with those two branches.
There can be only finitely many such strengths. Indeed at each one
at least two vertices maximize, and by nesting the least and greatest
sums of coordinates of these active vertices delimit a nontrivial
interval, ordered with disjoint interior across strengths. Its endpoints
belong to a finite set. Elsewhere the maximizing vertex is unique
and locally fixed, hence the pressure is analytic. Coincident changes
give one corner.

\subsection{General position and the two-base specialization}
\begin{proof}[Proof of Theorem~\ref{th:gp}]
First squeeze $e^{-nt}\Omega$ between centered cubes with fixed
multiples of $e^{-nt}$ as side lengths. These impose additional
coordinate strips in $m$ independent directions. They charge $mt$
and make all row restrictions below $t$ free. At physical levels
$v>t$ the single-order upper bound of Section~\ref{sec:order} uses
the rank of the active rows. This rank is $\min(m,|J|)$ on each
subset $J$. A set of at most $m$ earns no positive surplus by
\eqref{eq:cap}, and among larger sets all active rows together are
best. Thus the upper bound is
\[
 P_0+\sum_i w_i\min(t,\ell_i)-mt+
 \int_t^\infty\left[\sum_{\ell_i>v}w_i-m\right]_+\,dv .
\]
The integrand is the positive part of the nonincreasing slope in
\eqref{eq:gp}, giving precisely that maximum. For the lower bound
take a centered tent with all $m$ widths proportional to $e^{-nv}$,
$v\ge t$. The pins at each time form a prefix because the pinned
durations are $\min(1,v/\ell_i)$. The lower-bound argument of
Section~\ref{sec:basic} gives the expression in \eqref{eq:gp} at $v$.
This also covers $t$ beyond all log bases and the case of no used rows.

For $s>0$ on $(\ell_{j-1},\ell_j)$, with $\ell_0=0$, the slope is
\[
 D_j(s)=\sum_{i\ge j}g_i(s)/\ell_i-m .
\]
It increases from $-m$ to $d-j+1-m$ by \eqref{eq:large}. In fact
monotonicity of the gains already gives
\[
 D_j'(s)\ge \frac{G(0)-P_{j-1}'(s)}{\ell_d}>0
\]
by telescoping and full support of the equilibrium. The slopes decrease
strictly in $j$ at each positive $s$. Exactly those with $j\le d-m$
cross zero at finite positive strengths, in increasing order. At the
$j$th crossing the jump is $(\ell_j-\ell_{j-1})D_j'(s)>0$.
\end{proof}

For one parameter and bases $(2,3,5)$ the winning exponents away
from the crossings are $0,\log2,\log3$ in succession. At each
crossing the entire interval between the adjacent winners maximizes.
For two used bases it suffices at unit scale to compare $0,\log p$,
giving exactly \eqref{eq:two}.
For $0\le t\le\log p$ put
$\Delta=(B-A)/\log p+(M-B)/\log q-1$. The localized value is
\[
 A+t\Delta+(\log p-t)[\Delta]_+ .
\]
This is the same cutoff obtained by stopping the earlier two-base
scale calculation at $t$. At $\Delta=0$ every $v\in[t,\log p]$
is optimal in this range. For $\log p\le t\le\log q$ the value is
$B+t((M-B)/\log q-1)$, and for $t\ge\log q$ it is $M-t$.
For the mixed character
$\cos(2\pi(au+bv))$ with nonzero integers $a,b$, the product and
pinned integrals are independent of these coefficients by Haar
invariance under the integer multipliers. The unique crossing on this
ray therefore depends only on the bases. Shifting the orbit sums by one
time step changes the exponent by $O(1)$ before division by $n$.

\section{Realizing slopes and simultaneous upper tails}\label{sec:tails}

An unrestricted log moment limit alone can miss the required probability
lower bound. For example a variable equal to one with probability
$e^{-cn}$ and zero otherwise has limit $\max(0,\lambda-c)$, whereas
at $0<y<1$ the actual upper-tail cost is $c$ and the positive dual is
$cy$. Here the missing ingredient is the pressure on strips, including
their volume.

\begin{proof}[Proof of Theorem~\ref{th:tails}]
Pin zero rows and omit unused ones for the unrestricted problem, using
the resulting coordinates also for localization. Write
$D(u,\lambda)=D(u,\lambda\cdot G)$. The normalization by $|\Omega|$
does not affect any log rate. For fixed $u$, $D(u,\cdot)$ is analytic
and convex. On the positive cone the pressure is the maximum over the
finitely many vertices of a subdivision independent of $\lambda$.

Fix $\lambda>0$ and $z\in\partial\cL(\lambda)$. Then $z$ is a convex
combination of active vertex gradients. Indeed each directional
derivative of the maximum is the maximum of the corresponding active
derivatives, so separation from their convex hull would violate the
subgradient inequality. With these same coefficients $t_j$ and active
vertices $u^j$, put $u=\sum_j t_j u^j$. Concavity in the widths makes
$u$ optimal. The differentiable function
\[
 D(u,\mu)-\sum_j t_jD(u^j,\mu)
\]
is nonnegative throughout the open cone and vanishes at $\lambda$.
Its gradient there is zero. Thus the \emph{single} width $u$ satisfies
$\nabla_\lambda D(u,\lambda)=z$.

Take $0<r<1$. Each used marginal pin gain at $r\lambda$ is strictly
smaller than at $\lambda$ by Section~\ref{sub:thermo}. The finitely
many strict inequalities persist on a neighborhood of $r\lambda$
inside the cone. For any $v\ge u$ in the box, telescope extra pins at
each time level to get, on that neighborhood,
\[
 D(v,\mu)-D(u,\mu)\le D(v,\lambda)-D(u,\lambda)\le0 .
\]
By Theorem~\ref{th:main}, the integral on $\Omega_n(u)$ has limiting
log pressure $D(u,\mu)$ there. Weight the original uniform probability
by $\one_{\Omega_n(u)}\exp(n r\lambda\cdot Y_n)$ and divide by its
integral. Under this tilted law $Y_n$ concentrates exponentially at
$z_r=\nabla_\mu D(u,\mu)|_{\mu=r\lambda}$. Indeed for the upper
deviation by $\delta>0$ in component $j$, the exponential Markov bound
has upper rate
\[
 D(u,r\lambda+t e_j)-D(u,r\lambda)-t((z_r)_j+\delta)<0
\]
for small $t>0$. The lower deviation uses $-t e_j$ inside the cone.

As $r\uparrow1$, $z_r\to z$. For $r$ close to one take a ball of
radius $\rho$ about $z_r$ inside $O$. Undoing the tilt on the ball
gives a lower rate of at least
$D(u,r\lambda)-r\lambda\cdot z_r-\rho\|r\lambda\|$ for its original
probability. Send $\rho\downarrow0$ and then $r\uparrow1$, proving
\eqref{eq:local}.

For $y<G(0)$ let $I(y)$ be the supremum on the right of
\eqref{eq:tails} before negation. Markov's inequality gives the upper
bound $-I(y)$ for the weak event. For $\eta>0$ maximize
\[
 \lambda\cdot y-\cL(\lambda)+\eta\sum_{j=1}^k\log\lambda_j
 \qquad(\lambda>0).
\]
The all-pinned branch gives
$\cL(\lambda)\ge\lambda\cdot G(0)-c(L)$, so the expression tends to
$-\infty$ at infinity, and the logarithms exclude the finite boundary.
At an interior maximizer the vector with entries
$z_j=y_j+\eta/\lambda_j$ belongs to $\partial\cL(\lambda)$ by convex
optimality. Apply \eqref{eq:local} in the open target orthant. The
lower rate is at least
\[
 \cL(\lambda)-\lambda\cdot z
 =\cL(\lambda)-\lambda\cdot y-k\eta\ge-I(y)-k\eta .
\]
This loss is independent of how close the tilt comes to a face.
Let $\eta\downarrow0$ to prove both limits.
\end{proof}

\paragraph{An independent route under the circuit criterion.}
In the one-group case of Theorem~\ref{th:circuit} the preceding
proof also works using only the one-speed bound and the tent.
Indeed these give $\cL(\lambda)=\max B_\lambda=\max D(\cdot,\lambda)$
for $\lambda\ge0$, where $B_\lambda$ denotes $B$ for $\lambda\cdot G$.
For $\lambda>0$ all retained rows are used. The width $u$ realizing
$z$ also maximizes $B_\lambda$ and so has the time order proved in
the sufficiency argument. Hence $B_\mu(u)=D(u,\mu)$ throughout the
positive cone. On the same neighborhood of $r\lambda$ as above,
the chain weights at $\mu$ are at most those at $\lambda$. Thus
for $v\ge u$,
\[
 B_\mu(v)-B_\mu(u)\le B_\lambda(v)-B_\lambda(u)\le0.
\]
The constrained chain bound of Section~\ref{sec:order} and the
tent now give the required strip pressure. For general rows the
proof uses Theorem~\ref{th:main} on those strips.

\paragraph{Endpoint thresholds.}
A deterministic component may be checked directly and removed. For a
component still using a nonzero row, equality at its maximum forces
each of its characters to maximize at every time. Once $n$ is large
enough the Vandermonde congruences of Section~\ref{sub:thermo} force
a nonzero row into finitely many phases, a Lebesgue null event. Thus
even the weak inequality at such an endpoint requires separate treatment.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems,
substantially developed performant research and validation methods, and
oversaw the work. Astra 6.3 and generative AI assisted with mathematical
derivations, literature analysis, critique, and manuscript preparation. The
results are presented with written proofs. No human proof verification or
formalization is claimed.

\end{document}